\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\hypersetup{
 pdftitle={The discrete spherical maximal function in four dimensions},
 pdfauthor={Kevin Hughes and Mark Lewko}
}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\T}{\mathbb T}
\newcommand{\F}{\mathbb F}
\newcommand{\Q}{\mathbb Q}
\newcommand{\ind}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\wh}{\widehat}
\newcommand{\av}{\mathbb E}
\newcommand{\dd}{\,d}
\newcommand{\cU}{\mathcal U}
\newcommand{\cE}{\mathcal E}
\newcommand{\cG}{\mathcal G}
\newcommand{\cB}{\mathcal B}
\newcommand{\cQ}{\mathcal Q}
\newcommand{\cR}{\mathcal R}
\newcommand{\cI}{\mathcal I}
\newcommand{\cF}{\mathcal F}
\newcommand{\cN}{\mathcal N}
\newcommand{\cP}{\mathcal P}
\newcommand{\cZ}{\mathcal Z}
\newcommand{\cK}{\mathcal K}
\newcommand{\cD}{\mathcal D}
\newcommand{\cV}{\mathcal V}\newcommand{\cL}{\mathcal L}
\newcommand{\cS}{\mathcal S}
\newcommand{\bl}{\mathbf l}
\newcommand{\bu}{\mathbf u}
\allowdisplaybreaks[2]
\title{The discrete spherical maximal function\\ in four dimensions}
\author{Kevin Hughes \and Mark Lewko}
\date{}
\begin{document}
\maketitle

\begin{abstract}
We prove that the discrete spherical maximal function on $\Z^4$, with the supremum restricted to squared radii not divisible by four, is bounded on $\ell^s$ for every $s>2$. The range is sharp, and the result confirms a conjecture of the first author. The main difficulty lies with the circle method denominators comparable to the radius, for which the usual $\ell^2$ estimates give no decay. We exploit the fact that a single integer radius must be compatible with the congruences arising from every denominator. An elementary divisibility argument reduces the main estimate to two cases: radii given by a quadratic polynomial in the center, and sets of centers contained in a hyperplane modulo a suitable prime. The former are controlled by a finite field estimate proved by alternating two orthogonal projections, and the latter by Plancherel's theorem on a hyperplane.
\end{abstract}

\section{Introduction}

For $y\in\Z^4$ write $Q(y)=y\cdot y=y_1^2+y_2^2+y_3^2+y_4^2$. For a positive integer $n$ let
\[
 r_4(n)=\#\{y\in\Z^4:Q(y)=n\}
\]
denote the number of representations of $n$ as a sum of four squares, and for $f:\Z^4\to\C$ define the discrete spherical average
\[
 A_nf(x)=\frac{1}{r_4(n)}\sum_{Q(y)=n}f(x-y).
\]
Thus $n$ is the square of the radius; by abuse of language we shall also refer to $n$ itself as the radius. We consider the maximal function
\begin{equation}\label{eq:maximal}
 \mathcal M f(x)=\sup_{n\ge1,\ 4\nmid n}|A_nf(x)|,
\end{equation}
and prove the following.

\begin{theorem}\label{thm:main}
For every $2<s\le\infty$ there is a constant $C_s$ such that
\[
 \|\mathcal M f\|_{\ell^s(\Z^4)}\le C_s\|f\|_{\ell^s(\Z^4)}.
\]
\end{theorem}

The study of discrete analogues of Stein's spherical maximal theorem \cite{Stein} was initiated by Magyar \cite{Magyar}. In dimensions $d\ge5$, Magyar, Stein and Wainger \cite{MSW} proved that the discrete spherical maximal function, with the supremum taken over all radii, is bounded on $\ell^s(\Z^d)$ for $s>d/(d-2)$, and that this range is the best possible. At the endpoint $s=d/(d-2)$, Ionescu \cite{Ionescu} obtained a restricted weak type estimate, and the recent preprint of Lai and Liu \cite{LL} establishes the weak type estimate. A direct proof of the $\ell^2$ theorem, which avoids transference and the asymptotics of the multipliers, was given by Lyall, Magyar, Newman and Woolfitt \cite{LMNW}.

In dimension four the radii must be restricted. Jacobi's formula \cite[Theorem~386]{HW} states that
\begin{equation}\label{eq:jacobi}
 r_4(n)=8\sum_{d\mid n,\ 4\nmid d}d.
\end{equation}
In particular $r_4(4^j)=24$ for every $j\ge1$, so the maximal function of a point mass, taken over all radii, is at least $1/24$ at infinitely many points and lies in no $\ell^s$ space with $s<\infty$. When $4\nmid n$ every divisor of $n$ is counted, and the formula gives $r_4(n)\ge8n$. Hughes \cite[Conjecture~1.9]{Hughes} conjectured Theorem~\ref{thm:main} with the supremum taken over odd $n$. In his thesis \cite{HughesThesis} he proved an $\ell^2$ estimate for the maximal function over the dyadic range of radii $\Lambda\le n<2\Lambda$, with a loss of $(\log\Lambda)^2$; see also \cite[Theorem~6.2]{Hughes}. From this he deduced the off-diagonal bounds $\ell^r\to\ell^s$ for $s>2$ and $1\le r<s$ \cite[Theorem~1.10]{Hughes}, which also follow from Theorem~\ref{thm:main} and the nesting of the $\ell^r$ spaces. Estimates for the maximal function on $\Z^4$ over an infinite, but sparse, family of radii were obtained in \cite{HughesSparse}.

The formulation with odd radii is equivalent to ours. Let $m$ be odd. Since squares are congruent to $0$ or $1$ modulo $4$, every $y\in\Z^4$ with $Q(y)=2m$ has exactly two odd coordinates. For each of the three partitions $\pi$ of the four coordinates into two pairs, let $T_\pi$ denote the linear map which acts on each pair by $(a,b)\mapsto(a+b,a-b)$. Then $Q(T_\pi y)=2Q(y)$, and the lattice $T_\pi\Z^4$ consists of the vectors whose coordinates have the same parity within each pair. Hence every $y$ with $Q(y)=2m$ lies in $T_\pi\Z^4$ for exactly one $\pi$, the one which pairs its two odd coordinates, and the sphere $\{Q=2m\}$ is the disjoint union of the three sets $T_\pi\{Q=m\}$. In particular $r_4(2m)=3r_4(m)$, and
\[
 A_{2m}f(x)=\frac13\sum_\pi\frac1{r_4(m)}\sum_{Q(y)=m}f(x-T_\pi y).
\]
On each coset of $T_\pi\Z^4$ the inner average is the operator $A_m$ in the coordinates given by $T_\pi$. The estimate for the supremum over $n\equiv2\pmod 4$ therefore follows from the estimate for odd $n$.

The range $s>2$ is sharp. Let $\delta_0$ denote the indicator function of the origin. If $Q(x)$ is odd, then $\mathcal M\delta_0(x)\ge A_{Q(x)}\delta_0(x)=1/r_4(Q(x))$, and therefore
\[
 \|\mathcal M\delta_0\|_{\ell^2}^2\ge\sum_{n\ \mathrm{odd}}r_4(n)\cdot\frac1{r_4(n)^2}=\sum_{n\ \mathrm{odd}}\frac1{r_4(n)}.
\]
Since $\sum_{n<2N}r_4(n)\lesssim N^2$, the Cauchy--Schwarz inequality shows that the odd $n$ in each dyadic interval $[N,2N)$ contribute at least a positive absolute constant to this series, which therefore diverges. As $r_4(n)\ge1$, the same example shows that $\mathcal M$ is unbounded on $\ell^s$ for every $s\le2$.

We now describe the proof. Fix a dyadic scale $R$ and consider the squared radii $R^2\le n<4R^2$. As in \cite{MSW}, the circle method decomposes $A_n$ into pieces associated with the denominators $q\lesssim R$. We use the form of the circle method due to Heath-Brown \cite{HB}, in which all reduced fractions with a given denominator receive the same weight. In $d$ dimensions the piece with denominator $q$, viewed as a maximal operator over the dyadic range of radii, has $\ell^2$ norm $O(q^{1-d/2})$. When $d\ge5$ this is summable in $q$. When $d=4$ it is $O(q^{-1})$, and the sum over $q\lesssim R$ loses a logarithm, in agreement with the failure of the $\ell^2$ estimate. We show in Section~\ref{sec:small} that the denominators $q<R/(\log R)^{10}$ nevertheless contribute a maximal operator, with the supremum taken over all dyadic scales simultaneously, which is bounded on $\ell^2$. The argument follows \cite{MSW}, but logarithmic losses must be avoided throughout, and for this we group the reduced spatial frequencies and retain the exact normalization in \eqref{eq:jacobi}. This leaves the denominators $R/(\log R)^{10}\le q\lesssim R$, comparable to the radius, for which no decay in $q$ is available.

To treat these denominators we fix a squared radius $n(x)\in[R^2,4R^2)$ at each center $x$. Apart from smooth factors, which are removed in Lemma~\ref{lem:transfer}, the piece with denominator $q$ depends on $n(x)$ only through its residue modulo $q$. For a single $q$ these residues are arbitrary, and nothing better than the bound $O(q^{-1})$ can hold. The same integer $n(x)$ is, however, used at every denominator, and this is the source of our gain. Write $q=pm$ with $p$ a prime of moderate size, and group the centers in a cube of side $R$ according to the residue of $(x,n(x))$ modulo $m$. By the Chinese remainder theorem the piece with denominator $q$ factors into an operator modulo $m$, which is the same for all centers in a group, and a spherical average over $\F_p^4$ with a radius depending on the center. Two centers in the same group satisfy
\[
 x'=x+mh,\qquad m\mid n(x')-n(x),
\]
where $h\in\Z^4$ is small. Suppose that, for a given center $x$, the directions $h$ for which these relations hold for many $m$ lie in a proper subspace. Then, for most $q$, the centers in the group of $x$ lie in a hyperplane modulo $p$. The spherical averages over $\F_p^4$, with centers restricted to a hyperplane and with arbitrary radii, satisfy an $L^2$ estimate with a gain of $p^{-1/2}$. This follows from Plancherel's theorem on the hyperplane (Lemma~\ref{lem:flat}).

In the remaining case the relations hold for many $m$ in four independent directions. We show in Section~\ref{sec:integer} that the height bound $n(x)<4R^2$ then forces $n$ to agree with a quadratic polynomial, with rational coefficients of small denominator, on a large set of centers. The argument is elementary. On a line, the divisibility relations make a bounded integer multiple of a certain divided difference of $n$, at three nearby points and one distant point, an integer, and the height bound forces integers of this type to vanish. Iterating, we cover all but a small exceptional set of these centers by a small number of sets on which $n$ is a quadratic polynomial. We note that the example showing the failure of the $\ell^2$ estimate has this form, since $\mathcal M\delta_0(x)$ is attained at $n(x)=Q(x)$. The exceptional set is harmless: the critical periodic Strichartz estimate of Bourgain and Demeter \cite{BD} shows that a set of centers of small density makes a small contribution in $\ell^2$.

It remains to consider a set of centers on which $n(x)=P(x)$ for a quadratic polynomial $P$. Modulo a prime $p$ we are led to the spherical averages over $\F_p^4$ with radius $P(x)$ at the center $x$. The example above shows that this operator need not have small norm on $L^2(\F_p^4)$. We prove that its norm is $O(p^{-1/68})$ on functions which vanish on the zero set of $P$ (Lemma~\ref{lem:quad}). The proof expresses the operator in terms of two orthogonal projections on $L^2(\F_p^6)$, onto the functions supported on one quadric and onto the functions whose Fourier transform is supported on another. A power of the product of these projections is an average of unitary operators which normalize the Heisenberg group. We show that the associated symplectic matrices are equidistributed in a group which is large enough to average a quadratic phase, and the restriction on the input converts this into a gain. The zero set of $P$ has density $O(1/p)$, and the estimate can be applied successively in the coordinates of the different primes dividing $q$. For a bounded input this gives a power saving for almost all denominators on each quadratic subset. Interpolation with the Strichartz estimate then yields diagonal bounds on $\ell^s$, for $s$ above two, with a power saving in $R$. No estimate for an arbitrary radius function over a prime field is used, other than on hyperplanes.

The paper is organized as follows. Section~\ref{sec:integer} proves the statement on quadratic agreement, and Section~\ref{sec:finite} proves the finite field estimates. Section~\ref{sec:circle} sets up the circle method and reduces the large denominators to a local operator on cubes of side $R$, and Section~\ref{sec:large} combines the previous sections to estimate this operator and deduces Theorem~\ref{thm:main}. The small denominators are treated in Section~\ref{sec:small}.

Throughout the paper we write $e(t)=e^{2\pi it}$ and $e_q(t)=e(t/q)$. Norms on $\Z^4$ are taken with respect to counting measure. Norms on finite groups are also taken with respect to counting measure, unless the uniform probability measure is specified, and $\av$ denotes a uniform average. We write $X\lesssim Y$ to mean that $X\le CY$ for an absolute constant $C$, and subscripts indicate the allowed dependence of this constant. Constants denoted by $c$ and $C$ may change from line to line. By a quadratic polynomial we mean a polynomial of degree at most two. We write $|x|$ and $|x|_\infty$ for the Euclidean norm and the maximum norm of a vector $x$. The estimates for the divisor function and for sums over primes used below are the standard elementary ones, for which we refer to \cite[Chapters~18 and~22]{HW}.

\subsection*{Acknowledgments and AI usage}
The authors developed this work through conversations with ChatGPT. ChatGPT contributed to the mathematical arguments, their revision, and the preparation of the manuscript. Claude was used to check the arguments and to revise the exposition.

\section{Divisibility and quadratic agreement}\label{sec:integer}

In this section we prove the integer statement described in the introduction. Let $R$ be a positive integer and write
\[
 C_R=\{0,1,\ldots,R-1\}^4.
\]
We work with a real parameter $K$ and assume throughout the section that $K\ge K_0$ and $R\ge K^{C_0}$, where $K_0$ and $C_0$ are sufficiently large absolute constants. The notation $K^{O(1)}$ denotes a quantity bounded by $K^A$ for an absolute constant $A$, which may change from line to line; since $K\ge2$, absolute constant factors may be absorbed into this notation. Only finitely many such powers occur, so $C_0$ can be chosen at the end of the argument. We say that a polynomial with rational coefficients has \emph{denominator at most $D$} if there is a positive integer $D'\le D$ such that $D'$ times the polynomial has integer coefficients. The results of this section will be applied with $K=R^\eta$ for a small absolute constant $\eta>0$.

Let $n:C_R\to[R^2,4R^2)\cap\Z$. We call a vector $h\in\Z^4$ with $0<|h|_\infty\le K$ \emph{frequent at} $x\in C_R$ if there are at least $R/K$ integers $m\ge R/K$ such that
\begin{equation}\label{eq:cong}
 x+mh\in C_R\qquad\text{and}\qquad m\mid n(x+mh)-n(x).
\end{equation}

\begin{proposition}\label{prop:inverse}
Let $n:C_R\to[R^2,4R^2)\cap\Z$, and let $X\subseteq C_R$ be the set of points at which the frequent directions span $\R^4$. Then there are sets $\Omega_1,\ldots,\Omega_J\subseteq X$ and quadratic polynomials $P_1,\ldots,P_J\in\Q[x_1,\ldots,x_4]$ such that $J\le K^{O(1)}$, each $P_i$ has denominator at most $K^{O(1)}$,
\[
 n(x)=P_i(x)\quad\text{for }x\in\Omega_i,\qquad\text{and}\qquad\Big|X\setminus\bigcup_{i=1}^J\Omega_i\Big|\le\frac{R^4}K.
\]
\end{proposition}

The first step is one-dimensional. Three nearby values of $n$ determine a quadratic polynomial. We show that divisibility at many distant points forces this polynomial to agree with $n$ on a large set.

\begin{lemma}\label{lem:onedim}
Let $I$ be an interval of at most $R$ integers and let $n:I\to\Z$ satisfy $|n|\le4R^2$. Suppose that $X\subseteq I$ has at least $R/K^{30}$ elements and that, for every $i\in X$, there are at least $R/K$ points $j\in I$ with
\begin{equation}\label{eq:onedim-hyp}
 j-i\ge R/K\qquad\text{and}\qquad j-i\mid n(j)-n(i).
\end{equation}
Then there is a quadratic polynomial $P$ of denominator at most $K^{O(1)}$ such that $n(i)=P(i)$ for at least $|X|/(4K)$ points $i\in X$.
\end{lemma}

\begin{proof}
We say that $j\in I$ is a \emph{neighbor} of $i\in X$ if \eqref{eq:onedim-hyp} holds. The proof has five steps.

\medskip
\noindent\emph{Step 1: three nearby points with many common neighbors.} Each point of $X$ has at least $R/K$ neighbors, so the set of pairs $(i,j)\in X\times I$ with $j$ a neighbor of $i$ has at least $|X|R/K$ elements. Call $j\in I$ \emph{rich} if it is a neighbor of at least $|X|/(2K)$ points of $X$. The points which are not rich occur in at most $|I|\,|X|/(2K)\le R|X|/(2K)$ of the pairs, so at least $|X|R/(2K)$ pairs have a rich second coordinate. Let $X'$ be the set of $i\in X$ with at least $R/(4K)$ rich neighbors. Since a point has at most $R$ neighbors,
\[
 \frac{|X|R}{2K}\le|X'|R+|X|\frac{R}{4K},
\]
and therefore $|X'|\ge|X|/(4K)\ge R/(4K^{31})$. Cover $I$ by at most $2R/K^{35}$ intervals, each containing at most $K^{35}$ integers. One of them contains a set $X_0\subseteq X'$ with $|X_0|\ge K^4/8$.

For a rich point $j$, let $d_j$ be the number of points of $X_0$ of which $j$ is a neighbor. There are at most $R$ rich points, and $\sum_jd_j\ge|X_0|R/(4K)$. The function which equals $\binom t3$ for $t\ge2$ and vanishes for $0\le t\le2$ is convex and vanishes at the origin. By Jensen's inequality, and since $|X_0|/(4K)\ge K^3/32\ge4$,
\[
 \sum_j\binom{d_j}3\ge R\binom{|X_0|/(4K)}3\gtrsim\frac{R|X_0|^3}{K^3}.
\]
The left-hand side counts the pairs consisting of a three-element subset of $X_0$ and a rich common neighbor of its elements. Since $X_0$ has at most $|X_0|^3$ three-element subsets, there are points $i_1<i_2<i_3$ in $X_0$ and a set $N$ of rich common neighbors of $i_1,i_2,i_3$ with
\begin{equation}\label{eq:N-size}
 |N|\gtrsim R/K^3.
\end{equation}

\medskip
\noindent\emph{Step 2: the interpolating quadratic.} Translating $I$, we may assume that $i_1=0$. Then $0<i_2<i_3\le K^{35}$, and every $j\in N$ satisfies $R/K\le j\le R$. Let $P$ be the quadratic polynomial with $P(i_k)=n(i_k)$ for $k=1,2,3$, and set
\[
 T(t)=\prod_{k=1}^3(t-i_k),\qquad D=\prod_{k<l}(i_l-i_k)\le K^{105}.
\]
By Lagrange's formula,
\[
 P(t)=\sum_{k=1}^3\frac{n(i_k)}{T'(i_k)}\cdot\frac{T(t)}{t-i_k}.
\]
Each $D/T'(i_k)$ is, up to sign, the difference of the two points other than $i_k$, and is in particular an integer. Hence $DP$ has integer coefficients. We write
\[
 DP(t)=at^2+bt+c,\qquad|a|,|b|,|c|\le R^2K^{O(1)}.
\]
The partial fraction expansion $1/T(t)=\sum_k1/(T'(i_k)(t-i_k))$ and Lagrange's formula give, for every $j\in N$,
\begin{equation}\label{eq:J}
 E_j:=\frac{D\,(P(j)-n(j))}{T(j)}
 =\sum_{k=1}^3\frac{D}{T'(i_k)}\cdot\frac{n(i_k)-n(j)}{j-i_k}\in\Z.
\end{equation}
Indeed, each quotient $(n(i_k)-n(j))/(j-i_k)$ is an integer because $j$ is a neighbor of $i_k$. We note that this holds whether or not the three differences $j-i_k$ have common factors.

\medskip
\noindent\emph{Step 3: the leading coefficient.} A quadratic polynomial which interpolates three nearby values of size $R^2$ can be much larger than $R^2$ at a distant point. We first rule this out by bounding $a$, using differences of the integers $E_j$. Let $j\in N$. Since $i_2,i_3\le K^{35}\le j/2$,
\[
 \frac1{T(j)}=\frac1{j^3}\Big(1-\frac{i_2}j\Big)^{-1}\Big(1-\frac{i_3}j\Big)^{-1}
 =\frac1{j^3}+\frac{i_2+i_3}{j^4}+O\Big(\frac{K^{70}}{j^5}\Big).
\]
Multiplying by $DP(j)-Dn(j)$, and using $j\ge R/K$, $|n(j)|\le4R^2$ and the bounds for $a,b,c$, we obtain
\begin{equation}\label{eq:J-expansion}
 E_j=\frac aj+\frac{b'}{j^2}+O\Big(\frac{K^{O(1)}}R\Big),\qquad b'=b+a(i_2+i_3),\quad|b'|\le R^2K^{O(1)}.
\end{equation}
The gaps between consecutive elements of $N$ sum to at most $R$, so by \eqref{eq:N-size} at least $|N|/4$ of these gaps are at most $K^{O(1)}$. For consecutive elements $j<j+g$ of $N$ with such a gap, \eqref{eq:J-expansion} gives
\begin{equation}\label{eq:J-diff}
 \Delta:=E_{j+g}-E_j=-\frac{ag}{j(j+g)}+O\Big(\frac{K^{O(1)}}R\Big),
\end{equation}
since $|b'|\,(j^{-2}-(j+g)^{-2})\le2|b'|gj^{-3}\le K^{O(1)}/R$. Both $g$ and $\Delta$ are integers of size at most $K^{O(1)}$. By the pigeonhole principle some pair of values $(g,\Delta)$ occurs for at least $R/K^{O(1)}$ starting points $j$. For each of them, multiplying \eqref{eq:J-diff} by $j(j+g)\le2R^2$ gives
\begin{equation}\label{eq:kj}
 |\Delta j(j+g)+ag|\le RK^{O(1)}.
\end{equation}
Let $j<j'$ be the smallest and the largest of these starting points, so that $j'-j\ge R/K^{O(1)}$. Subtracting the two inequalities gives
\[
 |\Delta|\,(j'-j)(j'+j+g)\le RK^{O(1)}.
\]
Since $j'+j+g\ge R/K$, this yields $|\Delta|\le K^{O(1)}/R<1$, and therefore $\Delta=0$. Inserting this into \eqref{eq:kj} and using $g\ge1$, we conclude that
\begin{equation}\label{eq:a-bound}
 |a|\le RK^{O(1)}.
\end{equation}

\medskip
\noindent\emph{Step 4: agreement on a large set of neighbors.} By \eqref{eq:J-expansion} and \eqref{eq:a-bound}, $|E_j|\le K^{O(1)}$ for every $j\in N$. Hence there are an integer $E$ and a set $Y\subseteq N$ with $|Y|\ge R/K^{O(1)}$ such that $E_j=E$ for $j\in Y$, which by \eqref{eq:J} means that
\[
 n(j)=P(j)-\frac ED\,T(j)\qquad(j\in Y).
\]
The right-hand side is a cubic polynomial with leading coefficient $-E/D$. Choose $y_1<y_2<y_3<y_4$ in $Y$ with $y_{k+1}-y_k\ge|Y|/4$. The leading coefficient of a cubic is its third divided difference, so
\[
 \frac{|E|}D=\bigg|\sum_{k=1}^4\frac{n(y_k)}{\prod_{l\ne k}(y_k-y_l)}\bigg|\le\frac{16R^2}{(|Y|/4)^3}\le\frac{K^{O(1)}}R.
\]
Thus $|E|<1$, so $E=0$ and $n=P$ on $Y$.

\medskip
\noindent\emph{Step 5: agreement on $X$.} Let $i\in X$ and let $j\in Y$ be a neighbor of $i$. Then $j-i$ divides $n(j)-n(i)=P(j)-n(i)$. It also divides $D(P(j)-P(i))$, because $DP$ has integer coefficients. Hence
\[
 j-i\mid D\,(n(i)-P(i)).
\]
By \eqref{eq:a-bound} the integer on the right has absolute value at most $R^3K^{O(1)}\le R^4$. If it is not zero, it has at most $C_\eps R^{\eps}$ positive divisors, and so $i$ has at most $C_\eps R^\eps$ neighbors in $Y$. On the other hand every point of $Y$ is rich, so the number of pairs $(i,j)\in X\times Y$ with $j$ a neighbor of $i$ is at least $|X|\,|Y|/(2K)$. Since $|Y|\ge R/K^{O(1)}$, the points $i$ with $n(i)\ne P(i)$ account for at most $|X|\,|Y|/(4K)$ of these pairs, provided that $C_0$ is sufficiently large. Every other point of $X$ has at most $|Y|$ neighbors in $Y$. Therefore $n(i)=P(i)$ for at least $|X|/(4K)$ points of $X$. Undoing the translation does not change the denominator of $P$, which is at most $D\le K^{105}$.
\end{proof}

We next pass from lines to several variables. The following lemma shows that a function which is quadratic along the coordinate lines of a dense set agrees with a polynomial on a large subset.

\begin{lemma}\label{lem:lines}
Let $1\le d\le4$ and $A\ge1$, and suppose that $R\ge K^{C_A}$ for a sufficiently large constant $C_A$ depending only on $A$. Let $S$ be a subset of $\Z^d\cap[-RK^A,RK^A]^d$ with $|S|\ge R^d/K^A$. Let $n:S\to\Z$, and suppose that for every line $\ell$ parallel to a coordinate axis there is a quadratic polynomial in one variable, of denominator at most $K^A$, which agrees with $n$ on $S\cap\ell$. Then there are a set $S'\subseteq S$ with $|S'|\ge R^d/K^{O_A(1)}$ and a polynomial $P\in\Q[t_1,\ldots,t_d]$, of degree at most two in each variable and of denominator at most $K^{O_A(1)}$, such that $n=P$ on $S'$.
\end{lemma}

\begin{proof}
We argue by induction on $d$. When $d=1$ the set $S$ lies on a single line and the statement is the hypothesis. Let $d\ge2$ and write the points of $\Z^d$ as $(t,y)$ with $t\in\Z$ and $y\in\Z^{d-1}$. There are at most $(2RK^A+1)^{d-1}$ lines parallel to the $t$-axis which meet $S$, and each contains at most $2RK^A+1$ points of $S$. Discarding the lines which contain fewer than half the average number of points of $S$, we obtain at least $R^{d-1}/K^{O_A(1)}$ values of $y$ for which the line $\ell_y=\{(t,y):t\in\Z\}$ contains at least $R/K^{O_A(1)}$ points of $S$.

Fix such a $y$. The spans of the triples of consecutive points of $S\cap\ell_y$ sum to at most $2(2RK^A+1)$, so at least $R/K^{O_A(1)}$ of these triples have diameter at most $K^{O_A(1)}$. The number of triples $t_1<t_2<t_3$ of integers in $[-RK^A,RK^A]$ of such diameter is at most $RK^{O_A(1)}$. By the pigeonhole principle there are a triple $t_1<t_2<t_3$ and a set $Y_0\subseteq\Z^{d-1}$ with $|Y_0|\ge R^{d-1}/K^{O_A(1)}$ such that
\[
 (t_1,y),\ (t_2,y),\ (t_3,y)\in S\qquad\text{for every }y\in Y_0,
\]
and such that each line $\ell_y$ with $y\in Y_0$ contains at least $R/K^{O_A(1)}$ points of $S$.

The set $\{(t_1,y):y\in Y_0\}$ and the function $y\mapsto n(t_1,y)$ satisfy the hypotheses of the lemma in dimension $d-1$, with a larger value of $A$. By the induction hypothesis there are a set $Y_1\subseteq Y_0$ with $|Y_1|\ge R^{d-1}/K^{O_A(1)}$ and a polynomial $P_1$ of the required form with $n(t_1,y)=P_1(y)$ for $y\in Y_1$. Applying the induction hypothesis again to $y\mapsto n(t_2,y)$ on $Y_1$, and then to $y\mapsto n(t_3,y)$ on the resulting set, we obtain a set $Y_3\subseteq Y_0$ with $|Y_3|\ge R^{d-1}/K^{O_A(1)}$ and polynomials $P_1,P_2,P_3$ such that
\[
 n(t_k,y)=P_k(y)\qquad(y\in Y_3,\ k=1,2,3).
\]
Let $y\in Y_3$. By hypothesis a single quadratic polynomial in $t$ agrees with $n$ on $S\cap\ell_y$. It takes the values $P_k(y)$ at $t_k$, and so by Lagrange's formula it equals
\[
 P(t,y)=\sum_{k=1}^3P_k(y)\prod_{l\ne k}\frac{t-t_l}{t_k-t_l}.
\]
This polynomial has degree at most two in each variable, and its denominator is at most $K^{O_A(1)}$ because the differences $t_k-t_l$ are at most $K^{O_A(1)}$. It agrees with $n$ on the set $S'=\{(t,y)\in S:y\in Y_3\}$, which has at least $R^d/K^{O_A(1)}$ elements.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:inverse}]
It suffices to prove the following claim: if $X_1\subseteq X$ and $|X_1|\ge R^4/K$, then there are a set $\Omega\subseteq X_1$ with $|\Omega|\ge R^4/K^{O(1)}$ and a quadratic polynomial $P$ of denominator at most $K^{O(1)}$ with $n=P$ on $\Omega$. The proposition then follows by applying the claim repeatedly to the part of $X$ not yet covered, until fewer than $R^4/K$ points remain. Each application covers at least $R^4/K^{O(1)}$ new points, so there are at most $K^{O(1)}$ applications.

\medskip
\noindent\emph{Step 1: quadratics along four directions.} There are at most $(2K+1)^{16}$ quadruples of vectors $h\in\Z^4$ with $|h|_\infty\le K$. By the pigeonhole principle there are linearly independent vectors $h_1,\ldots,h_4$ and a set $X_2\subseteq X_1$ with $|X_2|\gtrsim R^4/K^{17}$ such that all four vectors are frequent at every point of $X_2$.

Consider the direction $h_1$. A coset of $\Z h_1$ which meets $C_R$ does so in a set of the form $\{x_0+\tau h_1:\tau\in I\}$, where $I$ is an interval of at most $R$ integers. Each such coset contains exactly one point $x\in C_R$ with $x-h_1\notin C_R$. For such a point there is an index $i$ such that the coordinate $x_i$ is one of the at most $K$ values nearest to the face of the cube determined by the sign of the $i$-th coordinate of $h_1$. Hence the number of these cosets is at most $4KR^3$. We discard the cosets which contain fewer than $R/K^{30}$ points of $X_2$; this removes at most $4R^4/K^{29}$ points. On each of the remaining cosets we apply Lemma~\ref{lem:onedim} to the function $\tau\mapsto n(x_0+\tau h_1)$ and the set of $\tau\in I$ with $x_0+\tau h_1\in X_2$. Its hypothesis \eqref{eq:onedim-hyp} holds because $h_1$ is frequent at every point of $X_2$. We keep the points of $X_2$ on the coset at which $n$ agrees with the resulting quadratic polynomial, and obtain a set $X^{(1)}\subseteq X_2$ with $|X^{(1)}|\gtrsim R^4/K^{18}$.

We repeat this for $h_2$, $h_3$ and $h_4$ in turn, starting each time from the set produced by the previous step. The neighbors in \eqref{eq:onedim-hyp} are taken from the whole cube and not from the current set, so the hypothesis of Lemma~\ref{lem:onedim} is preserved under passage to subsets. The loss of $4R^4/K^{29}$ points at each step is negligible when $K_0$ is sufficiently large. After the four steps we obtain a set $X^{(4)}\subseteq X_1$ with
\[
 |X^{(4)}|\gtrsim R^4/K^{21}
\]
and with the following property: on every coset $x_0+\Z h_i$, $1\le i\le4$, the function $\tau\mapsto n(x_0+\tau h_i)$ agrees on the points of $X^{(4)}$ with a quadratic polynomial in $\tau$ of denominator at most $K^{O(1)}$. Note that the vectors $h_i$ need not be primitive, and that we work throughout with the cosets of $\Z h_i$ rather than with the lines which contain them.

\medskip
\noindent\emph{Step 2: a polynomial of degree two in each variable.} Let $H$ be the matrix with columns $h_1,\ldots,h_4$. Its determinant is a nonzero integer with $|\det H|\lesssim K^4$, and $H\Z^4$ has index $|\det H|$ in $\Z^4$. Hence there is a point $x_0\in C_R$ such that the coset $x_0+H\Z^4$ contains at least $R^4/K^{O(1)}$ points of $X^{(4)}$. Write these points as $x=x_0+Ht$ with $t\in\Z^4$, and let $S$ be the resulting set of $t$. Since $t=H^{-1}(x-x_0)$ and the entries of $(\det H)H^{-1}$ are $O(K^3)$, we have $|t|_\infty\lesssim RK^3$ for $t\in S$. In the coordinates $t$ the cosets of $\Z h_i$ contained in $x_0+H\Z^4$ are the lines parallel to the $i$-th coordinate axis. Lemma~\ref{lem:lines} therefore applies to $S$ and to the function $t\mapsto n(x_0+Ht)$, with an absolute constant $A$, provided that $C_0$ is sufficiently large. We obtain a set $S'\subseteq S$ with $|S'|\ge R^4/K^{O(1)}$ and a polynomial $\widetilde P\in\Q[t_1,\ldots,t_4]$, of degree at most two in each variable and of denominator at most $K^{O(1)}$, such that $n(x_0+Ht)=\widetilde P(t)$ for $t\in S'$.

\medskip
\noindent\emph{Step 3: the total degree.} We show that $\widetilde P$ has total degree at most two. Suppose that its total degree is $l\ge3$, and let $\widetilde P_l$ be its homogeneous part of degree $l$. This is a nonzero polynomial of degree at most $l\le8$ in each variable, so it does not vanish identically on $\{0,1,\ldots,l\}^4$. Fix $v\in\{0,\ldots,l\}^4$ with $\widetilde P_l(v)\ne0$. Since the denominator of $\widetilde P$ is at most $K^{O(1)}$,
\begin{equation}\label{eq:lead-lower}
 |\widetilde P_l(v)|\ge K^{-O(1)}.
\end{equation}
The set $S'$ lies in a box of side $O(RK^3)$, which is met by at most $R^3K^{O(1)}$ cosets of $\Z v$. One of them, say $t_0+\Z v$, therefore contains at least $R/K^{O(1)}$ points of $S'$. The polynomial $\tau\mapsto\widetilde P(t_0+\tau v)$ has degree at most $l$, the coefficient of $\tau^l$ is $\widetilde P_l(v)$, and it takes values in $[R^2,4R^2)$ at $R/K^{O(1)}$ integers $\tau$. Choosing $l+1$ of these integers with mutual distances at least $R/K^{O(1)}$ and expressing the coefficient of $\tau^l$ as a divided difference, as in Step~4 of the proof of Lemma~\ref{lem:onedim}, we find that
\[
 |\widetilde P_l(v)|\le R^{2-l}K^{O(1)}\le R^{-1}K^{O(1)}.
\]
This contradicts \eqref{eq:lead-lower} when $C_0$ is sufficiently large.

\medskip
\noindent\emph{Step 4: conclusion.} Let $P(x)=\widetilde P(H^{-1}(x-x_0))$ and $\Omega=\{x_0+Ht:t\in S'\}$. Then $P$ is a quadratic polynomial, $n=P$ on $\Omega$, and $|\Omega|\ge R^4/K^{O(1)}$. The substitution multiplies the denominator by at most $(\det H)^2\lesssim K^8$. This proves the claim.
\end{proof}

\section{Finite field estimates}\label{sec:finite}

In this section we study the operators on $(\Z/q\Z)^4$ which arise from a single denominator $q$ in the circle method. We use counting measure throughout. A star on a sum indicates that the summation is restricted to the units modulo $q$, and
\[
 c_q(t)=\sideset{}{^*}\sum_{a\bmod q}e_q(at)
\]
denotes the Ramanujan sum. For $h:(\Z/q\Z)^4\to\C$, a unit $a$ and a residue $t$ modulo $q$, define
\begin{align}
 \cU_{q,a}h(x)&=q^{-2}\sum_ye_q(aQ(x-y))h(y),\notag\\
 D_{q,t}h(x)&=q^{-3}\sum_yc_q(Q(x-y)-t)h(y)
   =\frac1q\sideset{}{^*}\sum_ae_q(-at)\,\cU_{q,a}h(x).\label{eq:D-def}
\end{align}
When $q=1$ both operators are the identity. When $q=p$ is prime, $c_p(k)=p\ind_{p\mid k}-1$, and so
\begin{equation}\label{eq:D-prime}
 D_{p,t}h(x)=p^{-2}\sum_{Q(x-y)=t}h(y)-p^{-3}\sum_yh(y).
\end{equation}
Thus $D_{p,t}$ is essentially $p$ times the difference between the average over the sphere $\{y:Q(x-y)=t\}$, which has about $p^3$ points, and the average over $\F_p^4$. With this normalization the operators are bounded on $L^2$ uniformly in $p$. We record the basic properties of these operators.

\begin{lemma}\label{lem:pl}
Let $q\ge1$ and $h:(\Z/q\Z)^4\to\C$.
\begin{enumerate}
\item For every unit $a$ modulo $q$ we have $\|\cU_{q,a}h\|_2\le4\|h\|_2$, and $\|\cU_{q,a}h\|_2=\|h\|_2$ if $q$ is odd.
\item We have
\begin{equation}\label{eq:pl}
 \sum_{t\bmod q}\|D_{q,t}h\|_2^2
 =\frac1q\sideset{}{^*}\sum_a\|\cU_{q,a}h\|_2^2\le16\|h\|_2^2,
\end{equation}
and the constant $16$ may be replaced by $1$ if $q$ is odd.
\item Let $q=bm$ with $b$ and $m$ coprime, and identify $(\Z/q\Z)^4$ with $(\Z/b\Z)^4\times(\Z/m\Z)^4$. Then
\[
 D_{q,t}=D_{b,t\bmod b}\otimes D_{m,t\bmod m}.
\]
\end{enumerate}
\end{lemma}

\begin{proof}
Expanding $Q(x-y)=Q(x)-2x\cdot y+Q(y)$ gives
\[
 \cU_{q,a}h(x)=e_q(aQ(x))\cdot q^{-2}\sum_ye_q(-2ax\cdot y)\,e_q(aQ(y))h(y).
\]
Up to multiplication by phases, this is the unitary Fourier transform on $(\Z/q\Z)^4$ evaluated at $2ax$. If $q$ is odd, then $x\mapsto2ax$ is a bijection, and $\cU_{q,a}$ is unitary. In general this map is at most sixteen-to-one, which gives $\|\cU_{q,a}h\|_2^2\le16\|h\|_2^2$. This proves (1). For (2), fix $x$ and apply Parseval's identity in $t$ to the second expression in \eqref{eq:D-def}. This gives
\begin{equation}\label{eq:pl-pointwise}
 \sum_{t\bmod q}|D_{q,t}h(x)|^2=\frac1q\sideset{}{^*}\sum_a|\cU_{q,a}h(x)|^2,
\end{equation}
and \eqref{eq:pl} follows by summing over $x$ and applying (1). Finally, the Ramanujan sum is multiplicative, $c_{bm}(k)=c_b(k)c_m(k)$, and the residue of $Q(x-y)-t$ modulo $b$ depends only on the residues of $x$, $y$ and $t$ modulo $b$. Hence the kernel of $D_{q,t}$ is the product of the kernels of $D_{b,t}$ and $D_{m,t}$, which is (3).
\end{proof}

We note that \eqref{eq:pl} bounds the maximal function $\sup_t|D_{q,t}h|$ on $L^2$ with norm at most four. For a single denominator this cannot be improved in general. The two main lemmas of this section, Lemmas~\ref{lem:flat} and~\ref{lem:quad}, give a gain when $q=p$ is an odd prime, under additional hypotheses. The first restricts the centers to a hyperplane and allows every radius. The second takes the radius to be a quadratic polynomial in the center and restricts the input.

\subsection{Centers in a hyperplane}

\begin{lemma}\label{lem:flat}
Let $p$ be an odd prime, and let $\Gamma=\{x\in\F_p^4:\omega\cdot x=b\}$, where $\omega\in\F_p^4$ satisfies $Q(\omega)\ne0$. Then for every $h:\F_p^4\to\C$,
\[
 \sum_{x\in\Gamma}\ \sum_{t\in\F_p}|D_{p,t}h(x)|^2\le\frac2p\,\|h\|_2^2.
\]
\end{lemma}

\begin{proof}
The operators $D_{p,t}$ commute with translations, so we may assume that $b=0$. Since $Q(\omega)\ne0$, the vector $\omega$ does not lie in $\Gamma$, and every $y\in\F_p^4$ can be written uniquely as $y=z+v\omega$ with $z\in\Gamma$ and $v\in\F_p$. For $x\in\Gamma$ we have $\omega\cdot(x-z)=0$, and hence
\[
 Q(x-y)=Q(x-z)+Q(\omega)v^2.
\]
Let $c\ne0$. It follows that, for $x\in\Gamma$,
\[
 \cU_{p,c}h(x)=p^{-2}\sum_{z\in\Gamma}e_p(cQ(x-z))\,g_c(z),\qquad
 g_c(z)=\sum_{v\in\F_p}e_p(cQ(\omega)v^2)\,h(z+v\omega).
\]
The restriction of the dot product to $\Gamma$ is nondegenerate, again because $Q(\omega)\ne0$. As in the proof of Lemma~\ref{lem:pl}, the operator $g\mapsto p^{-3/2}\sum_{z\in\Gamma}e_p(cQ(x-z))g(z)$ is therefore unitary on $L^2(\Gamma)$. Thus
\[
 \sum_{x\in\Gamma}|\cU_{p,c}h(x)|^2=\frac1p\sum_{z\in\Gamma}|g_c(z)|^2.
\]
We sum over $c\ne0$, divide by $p$ and apply \eqref{eq:pl-pointwise}, and then add the term $c=0$ to the right-hand side. This gives
\[
 \sum_{x\in\Gamma}\sum_t|D_{p,t}h(x)|^2
 \le\frac1{p^2}\sum_{z\in\Gamma}\ \sum_{c\in\F_p}\Big|\sum_ve_p(cQ(\omega)v^2)h(z+v\omega)\Big|^2 .
\]
By orthogonality in $c$, the inner sum over $c$ equals $p\sum_r|\sum_{Q(\omega)v^2=r}h(z+v\omega)|^2$. The map $v\mapsto Q(\omega)v^2$ is at most two-to-one, so this is at most $2p\sum_v|h(z+v\omega)|^2$. Summing over $z\in\Gamma$ completes the proof.
\end{proof}

\subsection{Quadratic radii}

For a polynomial $P$ on $\F_p^4$ write
\[
 D_{p,P}h(x)=D_{p,P(x)}h(x),
\]
so that the radius at the center $x$ is $P(x)$. This operator need not have small norm. Indeed, for $P=Q$ and $h=\delta_0$ the function $D_{p,Q}\delta_0$ is the constant $p^{-3}c_p(0)=p^{-2}(1-1/p)$, whose $L^2$ norm is $1-1/p$. Thus a uniform gain requires a restriction on the input. In this example the input is supported on the zero set of $P$, and the next lemma shows that this is the only obstruction.

\begin{lemma}\label{lem:quad}
Let $p$ be an odd prime and let $P$ be a nonzero quadratic polynomial on $\F_p^4$. If $h:\F_p^4\to\C$ vanishes on $\{P=0\}$, then
\[
 \|D_{p,P}h\|_2\lesssim p^{-1/68}\|h\|_2 .
\]
\end{lemma}

The proof occupies the rest of this section. We first express $D_{p,P}$ in terms of a Fourier transform between two quadrics in $\F_p^6$. This bounds $\|D_{p,P}h\|_2^2$ by a matrix coefficient of a product of two orthogonal projections. The homogeneity of the construction spreads the mass of the input over the level sets of the second quadratic form. We then expand a power of the product of the projections into an average of unitary operators, and show that this average contains an average of the quadratic phases $e_p(sq_1)$ over all $s\in\F_p$, where $q_1$ denotes the second quadratic form. Such an average separates the level sets of $q_1$. We have made no attempt to optimize the exponent $1/68$.

\subsubsection*{The lift to six dimensions}
Assume that $\|h\|_2=1$. Let $V=\F_p^4\times\F_p\times\F_p$, with coordinates $z=(y,u,v)$, and consider the quadratic forms
\[
 q_0(y,u,v)=Q(y)-uv,\qquad q_1(y,u,v)=q_0(y,u,v)-P^{\mathrm h}(y,u),
\]
where $P^{\mathrm h}(y,u)=u^2P(y/u)$ denotes the homogenization of $P$, a quadratic form in $(y,u)$. Let
\[
 [z,z']=q_0(z+z')-q_0(z)-q_0(z')=2y\cdot y'-uv'-u'v
\]
be the bilinear form associated with $q_0$. It is nondegenerate. Define $f:V\to\C$ by
\[
 f\big(a(y,1,Q(y))\big)=(p-1)^{-1/2}h(y)\qquad(a\in\F_p^\times,\ y\in\F_p^4),
\]
and $f=0$ at all other points. The points $a(y,1,Q(y))$ are distinct, so $\|f\|_2=1$, and they lie on the cone $\{q_0=0\}$. At such a point $q_1=-a^2P(y)$. For $r\ne0$ and each $y$ there are at most two $a$ with $-a^2P(y)=r$, and for $r=0$ there are none unless $P(y)=0$, in which case $h(y)=0$. Hence
\begin{equation}\label{eq:spread}
 \max_{r\in\F_p}\sum_{q_1(z)=r}|f(z)|^2\le\frac2{p-1}.
\end{equation}
This is the only place where the hypothesis on $h$ is used.

Let $\cF g(w)=p^{-3}\sum_{z\in V}g(z)e_p([z,w])$, a unitary operator on $L^2(V)$. For $b\in\F_p^\times$ and $x\in\F_p^4$ consider the point $w=b(x,1,Q(x)-P(x))$. For $z=a(y,1,Q(y))$ we compute
\[
 [z,w]=ab\big(2x\cdot y-Q(x)+P(x)-Q(y)\big)=ab\big(P(x)-Q(x-y)\big).
\]
Summing first over $a\ne0$ therefore gives
\[
 \cF f(w)=\frac{(p-1)^{-1/2}}{p^{3}}\sum_yh(y)\,c_p\big(Q(x-y)-P(x)\big)=(p-1)^{-1/2}D_{p,P}h(x).
\]
The points $w=b(x,1,Q(x)-P(x))$ are distinct and lie on $\{q_1=0\}$. Summing over $b$ and $x$, we obtain
\begin{equation}\label{eq:lift}
 \|D_{p,P}h\|_2^2\le\sum_{q_1(w)=0}|\cF f(w)|^2=\langle\Pi T\Pi f,f\rangle,
\end{equation}
where $\Pi$ denotes multiplication by $\ind_{\{q_0=0\}}$ and $T=\cF^{-1}\ind_{\{q_1=0\}}\cF$. Here we used $\Pi f=f$. Both $\Pi$ and $T$ are orthogonal projections.

\subsubsection*{The projections as averages of unitary operators}
Let $A$ be the linear map on $V$ which is self-adjoint with respect to $[\cdot,\cdot]$ and satisfies $q_1(z)=[Az,z]/2$. Since $P^{\mathrm h}$ does not involve the variable $v$, the form $q_1$ is not zero, and so $A\ne0$. Let
\[
 \cR=\F_p[A],\qquad\cI=A\cR,\qquad k=\dim\cR,\qquad m=\dim\cI,\qquad\nu=k+2m.
\]
Thus $\cR$ is a commutative algebra of self-adjoint maps, $\cI$ is an ideal of $\cR$, and $\nu\le18$ by the Cayley--Hamilton theorem. For $B\in\cR$ let $M_B$ be the unitary operator
\[
 M_Bg(z)=e_p\big([Bz,z]/2\big)g(z).
\]
Since $[z,z]/2=q_0(z)$ and $[Az,z]/2=q_1(z)$, orthogonality of characters gives
\begin{equation}\label{eq:proj-avg}
 \Pi=\av_{s\in\F_p}M_{sI},\qquad T=\av_{t\in\F_p}\cF^{-1}M_{-tA}\cF.
\end{equation}
The operators $M_B$ and $\cF$ act by conjugation on the operators
\[
 \tau(\eta,\lambda)g(z)=e_p\big([\lambda,z-\eta/2]\big)\,g(z-\eta)\qquad(\eta,\lambda\in V),
\]
which generate the Heisenberg group of $V$. A direct computation, using that $B$ is self-adjoint, gives
\[
 M_B\,\tau(\eta,\lambda)\,M_B^{-1}=\tau(\eta,\lambda+B\eta),\qquad
 \cF\,\tau(\eta,\lambda)\,\cF^{-1}=\tau(-\lambda,\eta).
\]
We say that a unitary operator $S$ on $L^2(V)$ \emph{induces} the matrix $g$, acting on the column vector $(\eta,\lambda)$, if $S\tau(\eta,\lambda)S^{-1}=\tau(g(\eta,\lambda))$ for all $\eta,\lambda$. Thus $M_{sI}$ and $\cF^{-1}M_{-tA}\cF$ induce the matrices
\begin{equation}\label{eq:lu}
 \bl(s)=\begin{pmatrix}I&0\\sI&I\end{pmatrix},\qquad
 \bu(t)=\begin{pmatrix}I&tA\\0&I\end{pmatrix},
\end{equation}
respectively, and if $S_1$ and $S_2$ induce $g_1$ and $g_2$, then $S_1S_2$ induces $g_1g_2$. Two unitary operators which induce the same matrix differ by a scalar of modulus one. Indeed, their quotient commutes with every $\tau(\eta,\lambda)$. An operator which commutes with all modulations is a multiplication operator, and a multiplication operator which commutes with all translations is a constant.

Since $\Pi^2=\Pi$, we have $(\Pi T\Pi)^{17}=\Pi T\Pi T\cdots T\Pi$, with seventeen factors $T$. By \eqref{eq:proj-avg},
\begin{equation}\label{eq:expand}
 (\Pi T\Pi)^{17}=\av_{(s,t)\in\F_p^{18}\times\F_p^{17}}S(s,t),
\end{equation}
where $S(s,t)$ is a unitary operator which induces the matrix
\begin{equation}\label{eq:G-def}
 G(s,t)=\bl(s_1)\bu(t_1)\bl(s_2)\bu(t_2)\cdots\bu(t_{17})\bl(s_{18})
 =\begin{pmatrix}\alpha&\beta\\\gamma&\delta\end{pmatrix}.
\end{equation}

\subsubsection*{The matrix product}
The blocks of the matrices in \eqref{eq:lu} lie in the commutative ring $\cR$, and both matrices have determinant $I$ over $\cR$. Modulo the ideal $\cI$ the matrix $\bu(t)$ is the identity and $\bl(s)$ is lower triangular. Hence the blocks of $G(s,t)$ satisfy
\begin{equation}\label{eq:blocks}
 \alpha\delta-\beta\gamma=I,\qquad\alpha-I\in\cI,\qquad\beta\in\cI,\qquad\gamma\in\cR.
\end{equation}
The same relations hold, with the same proof, for the product of any initial segment of the factors in \eqref{eq:G-def}. The triple $(\alpha-I,\beta,\gamma)$ thus lies in the space $\cI\times\cI\times\cR$ of dimension $\nu$. The next lemma shows that it is nearly equidistributed there.

\begin{lemma}\label{lem:equi}
There are an absolute constant $C$ and a set $\cZ\subseteq\F_p^{35}$ with $|\cZ|\le Cp^{34}$ such that the following holds. For $(s,t)\notin\cZ$ the block $\alpha$ of $G(s,t)$ is invertible, and for every $(\alpha_0,\beta_0,\gamma_0)$ there are at most $Cp^{35-\nu}$ points $(s,t)\notin\cZ$ with $(\alpha,\beta,\gamma)=(\alpha_0,\beta_0,\gamma_0)$.
\end{lemma}

\begin{proof}
We regard the parameters as indeterminates, and consider the differential of the map $(s,t)\mapsto G(s,t)$, whose columns are the partial derivatives of $G$. By its generic rank we mean its rank over the field of rational functions in the parameters. The same notions apply to the product of any initial segment of the factors in \eqref{eq:G-def}.

We first show that the generic rank is at most $\nu$ for every such product. When all parameters vanish the product is the identity, so its block $\alpha$ is invertible over the field of rational functions. Differentiating the relation $\alpha\delta=I+\beta\gamma$ from \eqref{eq:blocks}, we find that every partial derivative $\partial$ satisfies
\[
 \partial\delta=\alpha^{-1}\big(\gamma\,\partial\beta+\beta\,\partial\gamma-\delta\,\partial\alpha\big).
\]
Hence the columns of the differential of the product are the images of the columns of the differential of $(\alpha-I,\beta,\gamma)$ under a single injective linear map over the field of rational functions. The two differentials therefore have the same generic rank, and this rank is at most $\nu$, because $(\alpha-I,\beta,\gamma)$ takes values in the $\nu$-dimensional space $\cI\times\cI\times\cR$.

We next show that the generic rank of the full product is exactly $\nu$. Let
\[
 X=\begin{pmatrix}0&0\\I&0\end{pmatrix},\qquad Y=\begin{pmatrix}0&A\\0&0\end{pmatrix},
\]
so that $\bl(s)=I+sX$ and $\bu(t)=I+tY$. The single factor $\bl(s_1)$ has generic rank one. We append the remaining factors two at a time, and claim that each pair increases the generic rank by at least one until it reaches $\nu$. Since $\nu\le18$ and seventeen pairs are appended, the claim implies that the full product has generic rank $\nu$.

To prove the claim, let $G'$ be a product of an initial segment ending in a factor $\bl$, with generic rank $r$, and suppose that $G'\bu(t)\bl(s)$ also has generic rank $r$. Setting the two new parameters equal to zero cannot increase the rank. At $t=s=0$ the columns of the differential of $G'\bu(t)\bl(s)$ are the partial derivatives of $G'$ together with $G'Y$ and $G'X$. Hence $G'X$ and $G'Y$ lie in the span of the partial derivatives of $G'$ over the field $\mathbb K$ of rational functions in the parameters of $G'$. In other words, there are derivations $\partial_X$ and $\partial_Y$ of $\mathbb K$, which are linear combinations over $\mathbb K$ of the partial derivatives, such that
\[
 \partial_XG'=G'X,\qquad\partial_YG'=G'Y.
\]
The commutator of two such derivations is again a linear combination over $\mathbb K$ of the partial derivatives, and
\[
 (\partial_X\partial_Y-\partial_Y\partial_X)G'=G'(XY-YX).
\]
Repeating this, we find that $G'Z$ lies in the span of the partial derivatives of $G'$ for every $Z$ in the Lie algebra generated by $X$ and $Y$. We compute this Lie algebra. First,
\[
 YX-XY=\begin{pmatrix}A&0\\0&-A\end{pmatrix},
\]
and the commutator of this matrix with an off-diagonal block matrix multiplies the upper right block by $2A$ and the lower left block by $-2A$. Starting from $Y$ and from $X$, and using that $p$ is odd, we obtain all the matrices with a single nonzero block which is in the upper right position and lies in $\cI$, or in the lower left position and lies in $\cR$. The commutator of $X$ with a matrix of the first kind, with upper right block $B\in\cI$, is the diagonal matrix with blocks $-B$ and $B$. Thus the Lie algebra contains the space
\[
 \left\{\begin{pmatrix}B&B'\\B''&-B\end{pmatrix}:\ B,B'\in\cI,\ B''\in\cR\right\},
\]
which has dimension $\nu$. Since $G'$ is invertible, the matrices $G'Z$ with $Z$ in this space span a space of dimension $\nu$ over $\mathbb K$. Hence $r\ge\nu$, which proves the claim. We note that $A$ was not assumed to be invertible.

We can now define the set $\cZ$. By the above, some $\nu\times\nu$ minor of the differential of $(s,t)\mapsto(\alpha-I,\beta,\gamma)$ is a nonzero polynomial in the parameters. Also $\det\alpha$ is a nonzero polynomial, since it equals one when all parameters vanish. Both polynomials have degree bounded by an absolute constant. Let $\cZ$ be the set of $(s,t)\in\F_p^{35}$ at which one of them vanishes. A nonzero polynomial of degree at most $D$ in $35$ variables has at most $Dp^{34}$ zeros in $\F_p^{35}$, and so $|\cZ|\le Cp^{34}$.

Fix a triple $(\alpha_0,\beta_0,\gamma_0)$, and fix the values of the $35-\nu$ parameters which do not correspond to columns of the chosen minor. The equation $(\alpha,\beta,\gamma)=(\alpha_0,\beta_0,\gamma_0)$ then becomes a system of $\nu$ polynomial equations of bounded degree in the remaining $\nu$ parameters, and at a solution outside $\cZ$ the Jacobian determinant of the system does not vanish. Such a solution is an isolated point of the solution set over the algebraic closure of $\F_p$; in particular none of the equations is constant in the remaining parameters. By B\'ezout's inequality \cite[Example~8.4.6]{Fulton} the number of isolated points is at most the product of the degrees of the equations, which is bounded by an absolute constant. Since only nonsingular solutions are counted, components of positive dimension cause no difficulty. There are $p^{35-\nu}$ choices of the fixed parameters, and the lemma follows.
\end{proof}

\subsubsection*{Averaging a quadratic phase}
We now complete the proof of Lemma~\ref{lem:quad}. Let $(s,t)\notin\cZ$. By \eqref{eq:blocks} and the invertibility of $\alpha$,
\[
 G(s,t)=\begin{pmatrix}I&0\\\gamma\alpha^{-1}&I\end{pmatrix}
        \begin{pmatrix}\alpha&\beta\\0&\alpha^{-1}\end{pmatrix}.
\]
The first factor is induced by $M_{\gamma\alpha^{-1}}$; note that $\gamma\alpha^{-1}\in\cR$, since the inverse of an invertible element of $\cR$ lies in $\cR$. For each pair $(\alpha,\beta)$ which occurs for some parameter outside $\cZ$, we choose one such parameter $(s^\circ,t^\circ)$, with blocks $(\alpha,\beta,\gamma^\circ)$, and put $S_{\alpha,\beta}=M_{\gamma^\circ\alpha^{-1}}^{-1}S(s^\circ,t^\circ)$. By the factorization above, this operator induces the second factor, which does not depend on $\gamma^\circ$. Then $S(s,t)$ and $M_{\gamma\alpha^{-1}}S_{\alpha,\beta}$ induce the same matrix, and hence
\[
 |\langle S(s,t)f,f\rangle|=|\langle M_{\gamma\alpha^{-1}}S_{\alpha,\beta}f,f\rangle|.
\]
We insert this into \eqref{eq:expand}. The parameters in $\cZ$ contribute at most $|\cZ|p^{-35}\lesssim p^{-1}$. For the remaining parameters we apply Lemma~\ref{lem:equi}, and note that for fixed $(\alpha,\beta)$ the map $\gamma\mapsto\gamma\alpha^{-1}$ is a bijection of $\cR$. This gives
\[
 \langle(\Pi T\Pi)^{17}f,f\rangle\lesssim\frac1p+p^{-\nu}\sum_{(\alpha,\beta)}\ \sum_{B\in\cR}|\langle M_BS_{\alpha,\beta}f,f\rangle|.
\]
There are at most $p^{2m}$ pairs $(\alpha,\beta)$, and $\nu=2m+k$ with $p^k=|\cR|$. Therefore
\begin{equation}\label{eq:reduced}
 \langle(\Pi T\Pi)^{17}f,f\rangle\lesssim\frac1p+\sup_{\|g\|_2=1}\av_{B\in\cR}|\langle M_Bg,f\rangle|.
\end{equation}
To estimate the average we split $\cR$ into cosets $\{B_0+sA:s\in\F_p\}$ of the line spanned by $A$. Since $[(B_0+sA)z,z]/2=[B_0z,z]/2+sq_1(z)$,
\[
 \langle M_{B_0+sA}g,f\rangle=\sum_{r\in\F_p}e_p(sr)\sum_{q_1(z)=r}(M_{B_0}g)(z)\overline{f(z)} .
\]
By orthogonality in $s$, the Cauchy--Schwarz inequality on each level set of $q_1$, and \eqref{eq:spread},
\[
 \av_{s\in\F_p}|\langle M_{B_0+sA}g,f\rangle|^2
 =\sum_r\Big|\sum_{q_1(z)=r}(M_{B_0}g)(z)\overline{f(z)}\Big|^2
 \le\|g\|_2^2\,\max_r\sum_{q_1(z)=r}|f(z)|^2\le\frac{2}{p-1}.
\]
Averaging over $B_0$ and applying the Cauchy--Schwarz inequality once more, we see that the supremum in \eqref{eq:reduced} is $O(p^{-1/2})$. Finally, $\Pi T\Pi$ is a positive semidefinite operator and $f$ is a unit vector, so the spectral theorem and Jensen's inequality give $\langle\Pi T\Pi f,f\rangle^{17}\le\langle(\Pi T\Pi)^{17}f,f\rangle$. Combining this with \eqref{eq:lift} and \eqref{eq:reduced}, we conclude that
\[
 \|D_{p,P}h\|_2^{34}\le\langle\Pi T\Pi f,f\rangle^{17}\le\langle(\Pi T\Pi)^{17}f,f\rangle\lesssim p^{-1/2},
\]
which is Lemma~\ref{lem:quad}.

\section{The circle decomposition and local estimates}\label{sec:circle}

Throughout the rest of the paper $R=2^j$ denotes a dyadic integer, which we assume to be sufficiently large, and we set
\[
 \cL=\log R,\qquad U=\cL^{10},\qquad\cN_R=\{n\in\Z:\ R^2\le n<4R^2,\ 4\nmid n\}.
\]
The quantities $\cL$ and $U$ depend on $R$, which should be kept in mind whenever a supremum over $R$ is taken. For $n\in\cN_R$ we write $t=n/R^2\in[1,4)$ and $\kappa(n)=n/r_4(n)$. Every divisor of such an $n$ is counted in \eqref{eq:jacobi}, so that
\begin{equation}\label{eq:kappa}
 \kappa(n)=\Big(8\sum_{d\mid n}\frac1d\Big)^{-1}\le\frac18.
\end{equation}

\subsection{The delta symbol}

We detect the equation $Q(x-y)=n$ with the smooth delta symbol of Heath-Brown \cite{HB}. Its important feature for us is that all reduced fractions with a given denominator receive the same weight, so that the Ramanujan sums $c_q$ appear. Fix a nonnegative function $w\in C_c^\infty((1,2))$ with integral one, and for $s>0$ and $z\in\R$ set
\begin{equation}\label{eq:h-def}
 h(s,z)=\sum_{j\ge1}\frac{w(sj)-w(|z|/(sj))}{sj},\qquad
 \gamma_R=R\Big/\sum_{j\ge1}w(j/R).
\end{equation}
The sum defining $\gamma_R^{-1}$ is a Riemann sum for the integral of $w$, so $\gamma_R\to1$ as $R\to\infty$. In particular $\gamma_R\le2$ for the large values of $R$ which we consider.

\begin{lemma}\label{lem:delta}
For every integer $k$,
\[
 \ind_{k=0}=\frac{\gamma_R}{R^{2}}\sum_{q\ge1}c_q(k)\,h\Big(\frac qR,\frac k{R^2}\Big).
\]
Moreover $h(s,z)=0$ whenever $s\ge\max\{2,|z|\}$.
\end{lemma}

\begin{proof}
If $s\ge2$ then $w(sj)=0$ for every $j\ge1$, and if $s\ge|z|$ then $|z|/(sj)\le1$ and $w(|z|/(sj))=0$. This proves the second assertion, and shows that the sums below are finite. With $s=q/R$ and $z=k/R^2$ the general term of \eqref{eq:h-def} is $R\,(w(qj/R)-w(|k|/(qjR)))/(qj)$. Grouping the terms according to $d=qj$ and using the identity $\sum_{q\mid d}c_q(k)=d\,\ind_{d\mid k}$, we obtain
\[
 \sum_{q\ge1}c_q(k)\,h\Big(\frac qR,\frac k{R^2}\Big)
 =R\sum_{d\ge1}\ind_{d\mid k}\Big(w\Big(\frac dR\Big)-w\Big(\frac{|k|}{dR}\Big)\Big).
\]
If $k\ne0$, the substitution $d\mapsto|k|/d$ shows that the right-hand side vanishes. If $k=0$, every $d$ divides $k$ and $w(0)=0$, so the right-hand side is $R\sum_dw(d/R)=R^2/\gamma_R$.
\end{proof}

Fix a smooth function $W$ on $\R^4$ which equals one on $\{1\le|y|\le2\}$ and is supported in $\{|y|<3\}$. For $n\in\cN_R$ and $q\ge1$ define
\begin{equation}\label{eq:Aq}
 A_n^qf(x)=\frac{\gamma_R\,\kappa(n)}{tR^4}\sum_{y\in\Z^4}f(y)\,c_q\big(Q(x-y)-n\big)\,
 W\Big(\frac{x-y}R\Big)\,h\Big(\frac qR,\,Q\Big(\frac{x-y}R\Big)-t\Big).
\end{equation}
If $Q(x-y)=n$ then $1\le|x-y|/R<2$, so the factor $W$ may be inserted in the definition of $A_n$ without changing it. Applying Lemma~\ref{lem:delta} with $k=Q(x-y)-n$, and noting that $1/r_4(n)=\kappa(n)/(tR^2)$, we obtain
\begin{equation}\label{eq:delta}
 A_nf=\sum_{q\le20R}A_n^qf\qquad(n\in\cN_R).
\end{equation}
Indeed, on the support of $W$ the second argument $z=Q((x-y)/R)-t$ of $h$ lies in $(-4,8)$, so the terms with $q\ge8R$ vanish by the last assertion of Lemma~\ref{lem:delta}. We keep the cruder range $q\le20R$ for convenience.

We record a Fourier bound for $h$. Fix a smooth function $\chi$ on $\R$ which equals one on $[-10,10]$ and is supported in $[-20,20]$, and let $h_s(z)=\chi(z)h(s,z)$. By the preceding remark, $h(q/R,\cdot)$ may be replaced by $h_{q/R}$ in \eqref{eq:Aq}.

\begin{lemma}\label{lem:hs}
For every $N\ge0$ and $0<s\le20$,
\begin{equation}\label{eq:hs}
 |\wh h_s(v)|\lesssim_N(1+s|v|)^{-N}\qquad(v\in\R).
\end{equation}
In particular $\|\partial_z^\nu h_s\|_\infty\lesssim_\nu s^{-1-\nu}$ for every integer $\nu\ge0$.
\end{lemma}

\begin{proof}
Let
\[
 \theta(v)=\int_0^\infty w(u)\frac{\dd u}u-\sum_{j\ge1}\frac1j\,w\Big(\frac{|v|}j\Big),\qquad
 E(s)=\sum_{j\ge1}\frac{w(sj)}{sj}-\frac1s\int_0^\infty w(u)\frac{\dd u}u .
\]
Then $h(s,z)=s^{-1}\theta(z/s)+E(s)$ by \eqref{eq:h-def}. The function $\theta$ is smooth, and it is constant on $[-1,1]$ because $w$ vanishes on $[0,1]$. We claim that $\theta$ is a Schwartz function. Let $g(u)=u^{-1}w(1/u)$, a smooth function supported in $(1/2,1)$ whose integral equals $\int w(u)\dd u/u$. For $|v|\ge1$ the sum in the definition of $\theta$ is $|v|^{-1}\sum_jg(j/|v|)$, and the Poisson summation formula gives
\[
 \theta(v)=-\sum_{l\ne0}\wh g(l|v|).
\]
Since $\wh g$ is a Schwartz function, $\theta$ and all its derivatives decay rapidly. Poisson summation applied to $u\mapsto w(u)/u$ similarly gives $|E(s)|\lesssim_Ns^N$ for $s\le1$, while $|E(s)|\lesssim1$ for $1\le s\le20$.

It follows that
\[
 \wh h_s(v)=\big(\wh\chi*\wh\theta(s\,\cdot\,)\big)(v)+E(s)\wh\chi(v).
\]
Both terms satisfy \eqref{eq:hs}: for the first we use the rapid decay of $\wh\theta$ and $\wh\chi$ together with the inequality $1+s|v|\le(1+s|u|)(1+20|v-u|)$, and for the second the bounds for $E(s)$. The last assertion follows from $\|\partial_z^\nu h_s\|_\infty\le\int|2\pi v|^\nu|\wh h_s(v)|\dd v$.
\end{proof}

The decomposition \eqref{eq:delta} is treated differently according to the size of $q$. The $\ell^2$ estimates which we need for the individual pieces are the following; recall that $U=(\log R)^{10}$ depends on $R$.

\begin{proposition}\label{prop:low}
The operators $A_n^q$ satisfy the following estimates.
\begin{enumerate}
\item For every $q\le20R$,
\[
 \Big\|\sup_{n\in\cN_R}|A_n^qf|\Big\|_{\ell^2(\Z^4)}\lesssim\frac1q\,\|f\|_{\ell^2(\Z^4)}.
\]
\item With the supremum taken over all sufficiently large dyadic $R$,
\[
 \Big\|\sup_R\,\sup_{n\in\cN_R}\Big|\sum_{q<R/U}A_n^qf\Big|\Big\|_{\ell^2(\Z^4)}\lesssim\|f\|_{\ell^2(\Z^4)}.
\]
\end{enumerate}
\end{proposition}

The proof is given in Section~\ref{sec:small}. The first part shows that each dyadic range of denominators contributes a bounded operator on $\ell^2$ at a given scale. The second part shows that the range $q<R/U$ contributes a maximal operator, with the supremum taken over all scales, which is bounded on $\ell^2$. The remaining denominators
\[
 \cQ=\cQ_R=\{q\in\Z:\ R/U\le q\le20R\}
\]
occupy only $O(\log\log R)$ dyadic ranges, but for these we need a gain, and the rest of this section prepares for it.

\subsection{A local operator}

Recall that $C_R=\{0,\ldots,R-1\}^4$, and let $C_R^+=\{-4R,\ldots,5R-1\}^4$ be the concentric cube of side $9R$. If $x\in C_R$ and $W((x-y)/R)\ne0$, then $y\in C_R^+$. We write $L^r_R$ for the $L^r$ norm, on either cube, with respect to the measure which assigns mass $R^{-4}$ to each point.

Let $n:C_R\to[R^2,4R^2)\cap\Z$ be an arbitrary function, and let $b=(b_q(x))$ be coefficients with $|b_q(x)|\le1$ for $q\in\cQ$ and $x\in C_R$. For $f:C_R^+\to\C$ and $x\in C_R$ define
\begin{equation}\label{eq:model}
 B_qf(x)=q^{-3}\sum_{y\in C_R^+}c_q\big(Q(x-y)-n(x)\big)f(y),\qquad
 Bf(x)=\frac1R\sum_{q\in\cQ}b_q(x)B_qf(x).
\end{equation}
The operators $B_q$ and $B$ depend on $n$ and $b$, and all our estimates for them will be uniform in these data. The next lemma shows that such estimates apply to the large denominators in \eqref{eq:delta}, restricted to a cube of side $R$, at the cost of a power of $U$.

\begin{lemma}\label{lem:transfer}
Let $x_0\in\Z^4$, let $n:x_0+C_R\to\cN_R$, and let $\Sigma\subseteq\cQ\times(x_0+C_R)$. For every $f:\Z^4\to\C$ and every $x\in x_0+C_R$,
\[
 \sum_{q:\,(q,x)\in\Sigma}A_{n(x)}^qf(x)=\sum_{k\in\Z^4}\frac{CU^9}{(1+|k|)^8}\,B^{(k)}f_k(x-x_0),
\]
where $C$ is an absolute constant, $f_k(y)=f(x_0+y)\,e(k\cdot y/(10R))$ for $y\in C_R^+$, and each $B^{(k)}$ is an operator of the form \eqref{eq:model} with the radius function $x\mapsto n(x_0+x)$ and with coefficients satisfying $|b^{(k)}_q(x)|\le1$ and $b_q^{(k)}(x)=0$ unless $(q,x_0+x)\in\Sigma$.
\end{lemma}

\begin{proof}
The kernel in \eqref{eq:Aq} depends only on $x-y$ and $n$, so we may assume that $x_0=0$. Fix $x\in C_R$ and $q\in\cQ$, and write $n=n(x)$, $t=n/R^2$ and $s=q/R$. The function
\[
 \Theta(\zeta)=W\Big(\frac xR-\zeta\Big)\,h_s\Big(Q\Big(\frac xR-\zeta\Big)-t\Big)\qquad(\zeta\in\R^4)
\]
is smooth and supported in the cube $(-3,4)^4$. Since $s\ge1/U$, Lemma~\ref{lem:hs} shows that its derivatives of order at most eight are $O(U^9)$. We expand $\Theta$ in a Fourier series on the cube $[-5,5)^4$,
\[
 \Theta(\zeta)=\sum_{k\in\Z^4}\wh\Theta(k)\,e\Big(\frac{k\cdot\zeta}{10}\Big),\qquad|\wh\Theta(k)|\lesssim\frac{U^9}{(1+|k|)^8},
\]
where the coefficients $\wh\Theta(k)$, which depend on $x$ and $q$, are estimated by integrating by parts. Taking $\zeta=y/R$ with $y\in C_R^+$ and inserting the expansion into \eqref{eq:Aq}, we obtain
\[
 A_n^qf(x)=\frac1R\sum_{k\in\Z^4}\frac{\gamma_R\,\kappa(n)\,q^3\,\wh\Theta(k)}{tR^3}\cdot q^{-3}\sum_{y\in C_R^+}c_q\big(Q(x-y)-n\big)f(y)\,e\Big(\frac{k\cdot y}{10R}\Big).
\]
The inner sum, with its factor $q^{-3}$, is $B_qf_k(x)$, and the modulated function $f_k$ depends on neither $q$ nor $x$. Since $q\le20R$, $t\ge1$, $\kappa(n)\le1$ and $\gamma_R\le2$, the coefficient $\gamma_R\kappa(n)q^3\wh\Theta(k)/(tR^3)$ is $O(U^9(1+|k|)^{-8})$. Summing over the $q$ with $(q,x)\in\Sigma$ gives the lemma.
\end{proof}

Since $\sum_k(1+|k|)^{-8}<\infty$ and $|f_k|=|f|$, a bound for the operators \eqref{eq:model} from $L^{r_1}_R$ to $L^{r_2}_R$, uniform in $n$ and $b$, implies the same bound, multiplied by $O(U^9)$, for the operator on the left-hand side of Lemma~\ref{lem:transfer} from $\ell^{r_1}(x_0+C_R^+)$ to $\ell^{r_2}(x_0+C_R)$ with the normalized measures.

We now record the basic estimates for the local operator. They are expressed through the \emph{folded input}
\begin{equation}\label{eq:fold}
 F_q(z)=\sum_{\substack{y\in C_R^+\\ y\equiv z\ (\mathrm{mod}\ q)}}f(y)\qquad(z\in(\Z/q\Z)^4),
\end{equation}
in terms of which
\begin{equation}\label{eq:fold-B}
 B_qf(x)=D_{q,n(x)}F_q(x\bmod q).
\end{equation}
For $q\in\cQ$, each residue class modulo $q$ has $O(U^4)$ representatives in $C_R^+$, and also in $C_R$. By the Cauchy--Schwarz inequality,
\begin{equation}\label{eq:fold-norm}
 \|F_q\|_2^2\lesssim U^4\|f\|_{\ell^2}^2,\qquad\|F_q\|_\infty\lesssim U^4\|f\|_\infty.
\end{equation}

\begin{lemma}\label{lem:basic}
The operators in \eqref{eq:model} satisfy the following estimates, uniformly in $n$ and $b$.
\begin{enumerate}
\item For every $q\in\cQ$ we have $\|B_qf\|_{L^2_R}\lesssim U^4\|f\|_{L^2_R}$.
\item If for every $x$ at most $\delta R$ of the coefficients $b_q(x)$ are nonzero, then $\|Bf\|_{L^2_R}\lesssim U^4\sqrt\delta\,\|f\|_{L^2_R}$. In particular $\|Bf\|_{L^2_R}\lesssim U^4\|f\|_{L^2_R}$.
\item For every $\eps>0$ we have $\|Bf\|_{L^3_R}\lesssim_\eps R^\eps\|f\|_{L^2_R}$.
\end{enumerate}
\end{lemma}

\begin{proof}
By \eqref{eq:fold-B}, the multiplicity of the residue classes in $C_R$, and \eqref{eq:pl},
\[
 \sum_{x\in C_R}|B_qf(x)|^2\lesssim U^4\sum_{u\in(\Z/q\Z)^4}\sup_\nu|D_{q,\nu}F_q(u)|^2\lesssim U^4\|F_q\|_2^2.
\]
Together with \eqref{eq:fold-norm} this gives (1). Under the hypothesis of (2), the Cauchy--Schwarz inequality gives $|Bf(x)|^2\le(\delta/R)\sum_{q\in\cQ}|B_qf(x)|^2$, and (2) follows from (1) since $|\cQ|\le20R$.

For (3), let
\[
 S(\alpha,\xi)=\sum_{y\in C_R^+}f(y)\,e\big(\alpha Q(y)+\xi\cdot y\big)\qquad((\alpha,\xi)\in\T\times\T^4).
\]
The Strichartz estimate of Bourgain and Demeter for the torus $\T^4$ at the critical exponent \cite[Theorem~2.4]{BD} states that, for every $\eps>0$,
\begin{equation}\label{eq:BD}
 \|S\|_{L^3(\T^5)}\lesssim_\eps R^\eps\|f\|_{\ell^2}.
\end{equation}
Expanding the Ramanujan sum in \eqref{eq:model} and the square $Q(x-y)$, we find
\[
 |B_qf(x)|\le q^{-3}\sideset{}{^*}\sum_a\Big|S\Big(\frac aq,-\frac{2ax}q\Big)\Big|,
 \qquad\text{so that}\qquad
 |Bf(x)|\le\sum_{q\in\cQ}\ \sideset{}{^*}\sum_a\frac1{Rq}\cdot q^{-2}\Big|S\Big(\frac aq,-\frac{2ax}q\Big)\Big|.
\]
The weights $1/(Rq)$ have total mass at most $20$. By H\"older's inequality and the bound $q\ge R/U$,
\begin{equation}\label{eq:L3-sum}
 \|Bf\|_{L^3_R}^3\lesssim\frac{U^7}{R^{12}}\sum_{q\in\cQ}\ \sideset{}{^*}\sum_a\ \sum_{x\in C_R}\Big|S\Big(\frac aq,-\frac{2ax}q\Big)\Big|^3.
\end{equation}
We claim that the sum on the right is $O(U^4R^6\|S\|_{L^3(\T^5)}^3)$. Consider the sample points $(a/q,-2ax/q)\in\T^5$, counted with multiplicity. Each box with one side of length $R^{-2}$ and four sides of length $R^{-1}$ contains $O(U^4)$ of them. Indeed, distinct reduced fractions with denominators at most $20R$ are separated by at least $(20R)^{-2}$, so an interval of length $R^{-2}$ contains $O(1)$ of the fractions $a/q$. For a fixed fraction $a/q$ and each coordinate, the residue $-2ax_i$ modulo $q$ takes each value for at most $2(U+1)$ integers $0\le x_i<R$, and an interval of length $R^{-1}$ contains at most $21$ points of $q^{-1}\Z/\Z$. On the other hand, the frequencies $(Q(y),y)$ of $S$ lie in a box with one side of length $O(R^2)$ and four sides of length $O(R)$. Hence $S=S*\Psi$ for a kernel $\Psi$ on $\T^5$ which is the periodization of a Schwartz function adapted to the dual box,
\[
 |\Psi(\alpha,\xi)|\lesssim_NR^6\big(1+R^2\|\alpha\|\big)^{-N}\big(1+R\|\xi\|\big)^{-N},
\]
where $\|\cdot\|$ denotes the distance to the nearest lattice point. Since $\|\Psi\|_{L^1}\lesssim1$, H\"older's inequality gives $|S|^3\lesssim|S|^3*|\Psi|$ pointwise. The sum of $|\Psi(\theta-\cdot)|$ over the sample points $\theta$ is $O(U^4R^6)$ uniformly, by the count above and the rapid decay. This proves the claim.

Combining the claim with \eqref{eq:L3-sum} and \eqref{eq:BD}, we obtain
\[
 \|Bf\|_{L^3_R}^3\lesssim_\eps\frac{U^{11}}{R^6}\,R^{3\eps}\|f\|_{\ell^2}^3=U^{11}R^{3\eps}\|f\|_{L^2_R}^3,
\]
since $\|f\|_{\ell^2}=R^2\|f\|_{L^2_R}$. Since $U^{11}\lesssim_\eps R^\eps$ and $\eps$ is arbitrary, this proves (3).
\end{proof}

\section{The large denominators}\label{sec:large}

In this section we estimate the local operators \eqref{eq:model} and complete the proof of Theorem~\ref{thm:main}. We fix a small absolute constant $\eta>0$ and set
\[
 K=R^\eta,\qquad Y=\exp(\cL^{1/4}),\qquad Z=K^{1/10}.
\]
The constant $\eta$ is chosen so that Proposition~\ref{prop:inverse} applies with this value of $K$ for all large $R$, and so that the number of polynomials in its conclusion, and their denominators, are at most $R^{1/1000}$. These quantities are bounded by a fixed power of $K$, so this holds if $\eta$ is small. Implied constants may depend on $\eta$. We assume throughout that $R$ is sufficiently large in terms of $\eta$; in particular $K\ge K_0$, $2<Y\le Z$ and $UZ\le K$.

Let $n:C_R\to[R^2,4R^2)\cap\Z$ be given. We divide the centers into three classes, in terms of the frequent directions defined in Section~\ref{sec:integer}. Let $X\subseteq C_R$ be the set of centers at which the frequent directions span $\R^4$. Proposition~\ref{prop:inverse} provides sets $\Omega_1,\ldots,\Omega_J\subseteq X$, which we may assume to be disjoint, and quadratic polynomials $P_1,\ldots,P_J$ of denominator at most $R^{1/1000}$, with $J\le R^{1/1000}$, such that $n=P_i$ on $\Omega_i$. Let
\[
 \cE=X\setminus\bigcup_{i=1}^J\Omega_i,\qquad\cG=C_R\setminus X,
\]
so that $C_R$ is the disjoint union of the sets $\Omega_i$, $\cE$ and $\cG$, and $|\cE|\le R^4/K$. We estimate the operator $B$ of \eqref{eq:model} on each of the three classes. The exceptional set $\cE$ is treated at once by Lemma~\ref{lem:basic}.

\begin{lemma}\label{lem:E}
For every $\eps>0$ we have $\|\ind_{\cE}Bf\|_{L^2_R}\lesssim_\eps K^{-1/6}R^\eps\|f\|_{L^2_R}$.
\end{lemma}

\begin{proof}
By H\"older's inequality and the third part of Lemma~\ref{lem:basic},
\[
 \|\ind_\cE Bf\|_{L^2_R}\le\Big(\frac{|\cE|}{R^4}\Big)^{1/6}\|Bf\|_{L^3_R}\lesssim_\eps K^{-1/6}R^\eps\|f\|_{L^2_R}.\qedhere
\]
\end{proof}

\subsection{Quadratic subsets}

On the sets $\Omega_i$ we use Lemma~\ref{lem:quad}. That lemma requires the input to vanish on the zero set of the polynomial, and for this reason the next estimate is stated for bounded inputs: the part of a bounded function which is supported on the zero sets of $P$ modulo many primes is small in $L^2$.

\begin{lemma}\label{lem:gain}
Let $\Omega\subseteq C_R$ be nonempty, and suppose that $n(x)=P(x)$ for $x\in\Omega$, where $P$ is a quadratic polynomial of denominator at most $R^{1/1000}$. If $b_q(x)=0$ for all $q$ and all $x\notin\Omega$, then
\begin{equation}\label{eq:gain}
 \|Bf\|_{L^2_R}\lesssim R^{-1/100}\|f\|_\infty.
\end{equation}
\end{lemma}

\begin{proof}
We may assume that $\|f\|_\infty\le1$. Let $\Delta\le R^{1/1000}$ be a positive integer such that $\Delta P$ has integer coefficients. Fix a center $x_0\in\Omega$ and put $M=2\Delta n(x_0)$, so that $0<M\le R^4$.

Fix $q\in\cQ$. Let $q_1=q_1(q)$ be the product of the primes $p$ which divide $q$ exactly once and do not divide $M$, and let $m=q/q_1$. Then $q_1$ is odd and squarefree, and coprime to $m$. For a prime $p\mid q_1$ we have $p\nmid\Delta$, so the reduction $\bar P_p=\Delta^{-1}(\Delta P)\bmod p$ is a well defined quadratic polynomial on $\F_p^4$. For $x\in\Omega$ the identity $\Delta n(x)=(\Delta P)(x)$ between integers shows that
\begin{equation}\label{eq:radius-mod-p}
 n(x)\equiv\bar P_p(x\bmod p)\pmod p.
\end{equation}
Taking $x=x_0$ and recalling that $p\nmid n(x_0)$, we see that $\bar P_p$ is not the zero polynomial.

We identify $(\Z/q\Z)^4$ with the product of the spaces $\F_p^4$ over $p\mid q_1$ and of $(\Z/m\Z)^4$, and write $(u,v)$ for the corresponding coordinates of a point, with $u=(u_p)_{p\mid q_1}$. By the third part of Lemma~\ref{lem:pl}, the operator $D_{q,\nu}$ is the tensor product of the operators $D_{p,\nu\bmod p}$ and of $D_{m,\nu\bmod m}$. Let $F_q$ be the folded input \eqref{eq:fold}, and define
\[
 \Phi_q(\,\cdot\,,z)=\Big(\bigotimes_{p\mid q_1}D_{p,\bar P_p}\Big)F_q(\,\cdot\,,z)\qquad(z\in(\Z/m\Z)^4),
\]
where $D_{p,\bar P_p}$ is the operator of Lemma~\ref{lem:quad}, acting in the coordinate $u_p$. By \eqref{eq:fold-B} and \eqref{eq:radius-mod-p}, for every $x\in\Omega$ with residue $(u,v)$ modulo $q$,
\begin{equation}\label{eq:order}
 B_qf(x)=D_{m,n(x)}\big[\Phi_q(u,\,\cdot\,)\big](v).
\end{equation}
Thus the prime field operators may be applied to the input first. The residue of $n(x)$ modulo $m$ can still depend on $x$ arbitrarily, and will be treated by \eqref{eq:pl}.

We estimate $\Phi_q$ in $L^2$ with respect to the uniform probability measure on $(\Z/q\Z)^4$. For a set $\cS$ of primes dividing $q_1$, let $F_q^{\cS}$ denote the restriction of $F_q$ to the set of points $(y,z)$ such that $\bar P_p(y_p)=0$ for $p\in\cS$ and $\bar P_p(y_p)\ne0$ for the primes $p\mid q_1$ outside $\cS$. Then $F_q=\sum_{\cS}F_q^{\cS}$. A nonzero quadratic polynomial on $\F_p^4$ has at most $2p^3$ zeros, and $\|F_q\|_\infty\lesssim U^4$ by \eqref{eq:fold-norm}. Hence
\[
 \|F_q^{\cS}\|_{L^2}\lesssim U^4\prod_{p\in\cS}(2/p)^{1/2}.
\]
We now apply the operators $D_{p,\bar P_p}$ to $F_q^{\cS}$ one coordinate at a time. An operator acting in one coordinate preserves the property that a function vanishes whenever $\bar P_{p'}(y_{p'})=0$, for each of the other primes $p'$. For $p\notin\cS$ we may therefore apply Lemma~\ref{lem:quad} on each fiber, which gives a factor $Cp^{-1/68}$. For $p\in\cS$ we use that $D_{p,\bar P_p}$ has norm at most one, by \eqref{eq:pl}. Summing over $\cS$ we obtain
\[
 \|\Phi_q\|_{L^2}\lesssim U^4\prod_{p\mid q_1}\big(Cp^{-1/68}+(2/p)^{1/2}\big)
 \le U^4(C+2)^{\omega(q_1)}q_1^{-1/68}\lesssim_\eps R^\eps q_1^{-1/68},
\]
where $\omega(q_1)\lesssim \cL/\log\cL$ is the number of prime factors of $q_1$.

Each point of $(\Z/q\Z)^4$ is the residue of at most $(R/q+1)^4$ centers $x\in C_R$. By \eqref{eq:order} and \eqref{eq:pl} applied to the function $\Phi_q(u,\,\cdot\,)$ for each $u$,
\[
 \sum_{x\in\Omega}|B_qf(x)|^2\le\Big(\frac Rq+1\Big)^4\sum_{u}\sum_{\nu\bmod m}\big\|D_{m,\nu}\big[\Phi_q(u,\,\cdot\,)\big]\big\|_2^2
 \le16\,(R+q)^4\,\|\Phi_q\|_{L^2}^2,
\]
where the last norm is again taken with respect to the probability measure. Since $q\le20R$, we conclude that
\[
 \|\ind_\Omega B_qf\|_{L^2_R}\lesssim\|\Phi_q\|_{L^2}\lesssim_\eps R^\eps q_1(q)^{-\rho},\qquad\rho=\frac1{68}.
\]

It remains to sum over $q$. Every $q$ factors uniquely as $q=q_1q_2q_3$, where $q_2$ is the product of the primes which divide $q$ exactly once and divide $M$, and $q_3$ is the product of the prime powers $p^j$ exactly dividing $q$ with $j\ge2$. Here $q_2\mid M$, and $q_3$ is of the form $k^2l^3$. Therefore
\[
 \frac1R\sum_{q\in\cQ}q_1(q)^{-\rho}\le\frac1R\sum_{q_2\mid M}\sum_{q_3}\sum_{q_1\le20R/(q_2q_3)}q_1^{-\rho}
 \lesssim R^{-\rho}\sum_{q_2\mid M}q_2^{\rho-1}\sum_{q_3}q_3^{\rho-1}\lesssim_\eps R^{-\rho+\eps}.
\]
In the last step we used that $M\le R^4$ has $O_\eps(R^\eps)$ divisors, and that the series over $q_3$ converges, since it is at most $\sum_{k,l\ge1}k^{-2+2\rho}l^{-3+3\rho}$. Since $b_q$ is supported in $\Omega$, Minkowski's inequality in \eqref{eq:model} gives $\|Bf\|_{L^2_R}\lesssim_\eps R^{-1/68+2\eps}$, which proves \eqref{eq:gain}.
\end{proof}

\subsection{Exceptional denominators}

For the centers in $\cG$ a single prime factor of moderate size suffices, and we first remove the denominators which have no such factor. Let $\cB=\cB_R$ be the set of $q\in\cQ$ for which there is no prime $p\in[Y,Z]$ which divides $q$ exactly once. This set depends only on $R$.

\begin{lemma}\label{lem:exception}
We have
\begin{equation}\label{eq:exception}
 \sum_{q\in\cB}\frac1q\lesssim \cL^{-3/4}\log\cL.
\end{equation}
\end{lemma}

\begin{proof}
The set $\cQ$ is covered by $O(\log\cL)$ intervals $[N,2N)$ with $R/U\le N\le20R$, so it suffices to show that each such interval contains $O(N\cL^{-3/4})$ elements of $\cB$. An element of $\cB$ either is divisible by $p^2$ for some prime $p\in[Y,Z]$, or has no prime factor in $[Y,Z]$. The number of $q<2N$ of the first kind is at most $\sum_{p\ge Y}2N/p^2\lesssim N/Y\lesssim N\cL^{-3/4}$.

Consider the $q\in[N,2N)$ all of whose prime factors are less than $Y$. Summing $\log q$ over these $q$ and writing $\log q$ as a sum over the prime powers dividing $q$, we obtain
\[
 \sum_q\log q\le\sum_{p<Y}\sum_{j\ge1}\frac{2N\log p}{p^j}\lesssim N\log Y.
\]
Since $\log q\ge\log N\gtrsim\cL$, there are $O(N\log Y/\cL)=O(N\cL^{-3/4})$ such $q$.

The remaining elements of $\cB\cap[N,2N)$ can be written as $q=pb$, where $p>Z$ is prime and $b$ has no prime factor in $[Y,Z]$. For each $b$ the prime $p$ lies in $[N/b,2N/b)$, where $N/b>Z/2$, and Chebyshev's bound gives $O(N/(b\log Z))$ choices. By Mertens' estimate,
\[
 \sum_b\frac1b\le\prod_{p<Y}\Big(1-\frac1p\Big)^{-1}\prod_{Z<p\le40R}\Big(1-\frac1p\Big)^{-1}\lesssim\log Y\cdot\frac{\log R}{\log Z}\lesssim\log Y.
\]
Since $\log Z=\eta\cL/10$, the number of these $q$ is $O(N\log Y/\cL)=O(N\cL^{-3/4})$.
\end{proof}

By the first part of Proposition~\ref{prop:low}, the denominators in $\cB$ contribute a maximal operator of norm $O(\cL^{-3/4}\log\cL)$ on $\ell^2(\Z^4)$ at scale $R$, which is square summable over the dyadic scales. This will allow us to discard them. It is important here that $\cB$ does not depend on the center, and that the estimate is applied to \eqref{eq:delta} directly, before the loss of a power of $U$ in Lemma~\ref{lem:transfer}.

\subsection{The remaining centers}

\begin{lemma}\label{lem:G}
Suppose that $b_q(x)=0$ unless $x\in\cG$ and $q\in\cQ\setminus\cB$. Then
\begin{equation}\label{eq:G}
 \|Bf\|_{L^2_R}\lesssim U^4\big((\cL/Y)^{1/2}+U^2K^{-1/4}\big)\|f\|_{L^2_R}.
\end{equation}
\end{lemma}

\begin{proof}
For each $q\in\cQ\setminus\cB$ fix a prime $p=p(q)\in[Y,Z]$ which divides $q$ exactly once, and let $m=m(q)=q/p$, so that $p$ is odd and coprime to $m$. For each $x\in\cG$ the frequent directions at $x$ span a proper subspace of $\R^4$, and we fix a nonzero vector $\omega_x\in\Z^4$ which is orthogonal to all of them and satisfies $|\omega_x|_\infty\le6K^3$. Such a vector is obtained by choosing a maximal linearly independent set of frequent directions, extending it by coordinate vectors to three independent vectors, and taking the $3\times3$ minors of the resulting matrix. In particular
\[
 1\le Q(\omega_x)\le144K^6.
\]

Throughout the proof, a pair $(q,x)$ consists of a denominator $q\in\cQ\setminus\cB$ and a center $x\in\cG$. We first discard two sets of pairs. Let $\Sigma_1$ be the set of pairs for which $p(q)$ divides $Q(\omega_x)$. The integer $Q(\omega_x)$ has $O(\cL)$ prime factors, and each prime $p\ge Y$ divides at most $20R/Y$ of the integers $q\le20R$. Hence for each $x$ there are $O(R\cL/Y)$ values of $q$ with $(q,x)\in\Sigma_1$.

Let $\Sigma_2$ be the set of pairs $(q,x)$ for which there is a center $y\in C_R$, $y\ne x$, such that
\[
 y\equiv x\pmod m,\qquad n(y)\equiv n(x)\pmod m,
\]
and the vector $h=(y-x)/m$ is not frequent at $x$. Here $m\ge R/(UZ)\ge R/K$, and so $0<|h|_\infty<UZ\le K$. Fix $x$ and such a vector $h$. Since $h$ is not frequent at $x$, fewer than $R/K$ integers $m\ge R/K$ satisfy \eqref{eq:cong}, and each of them equals $m(q)$ for at most $Z$ values of $q$. As there are at most $(2UZ+1)^4$ vectors $h$, for each $x$ the number of $q$ with $(q,x)\in\Sigma_2$ is
\[
 O\big((UZ)^4\cdot Z\cdot R/K\big)=O\big(U^4K^{-1/2}R\big).
\]
It is here that we use that the same integer $n(x)$ occurs for all denominators. By the second part of Lemma~\ref{lem:basic}, the pairs in $\Sigma_1\cup\Sigma_2$ contribute an operator whose norm on $L^2_R$ is bounded by the right-hand side of \eqref{eq:G}.

We now fix $q$ and consider the set $\cG_q$ of centers $x\in\cG$ with $(q,x)\notin\Sigma_1\cup\Sigma_2$. We identify $(\Z/q\Z)^4$ with $\F_p^4\times(\Z/m\Z)^4$, and write $(u,v)$ for the residue of a center $x$. For $v\in(\Z/m\Z)^4$ and $\nu\in\Z/m\Z$ define
\[
 \Psi_{v,\nu}(z)=D_{m,\nu}\big[F_q(z,\,\cdot\,)\big](v)\qquad(z\in\F_p^4).
\]
By \eqref{eq:fold-B} and the third part of Lemma~\ref{lem:pl},
\[
 B_qf(x)=D_{p,n(x)}\Psi_{v,\nu}(u)\qquad\text{whenever }x\equiv v\text{ and }n(x)\equiv\nu\pmod m.
\]
We group the centers in $\cG_q$ according to the pair $(v,\nu)$. Consider one group, and let $x_0$ be one of its elements. If $x\ne x_0$ belongs to the same group, then $(x-x_0)/m$ is frequent at $x_0$, because $(q,x_0)\notin\Sigma_2$. Hence $\omega_{x_0}\cdot(x-x_0)=0$. It follows that the residues modulo $p$ of the centers in the group lie in the hyperplane
\[
 \Gamma=\{u\in\F_p^4:\ \omega_{x_0}\cdot u=\omega_{x_0}\cdot x_0\},
\]
and $Q(\omega_{x_0})\ne0$ in $\F_p$, because $(q,x_0)\notin\Sigma_1$. Each point of $(\Z/q\Z)^4$ is the residue of at most $(U+1)^4$ centers. Lemma~\ref{lem:flat}, which allows an arbitrary radius at each center, therefore shows that the sum of $|B_qf(x)|^2$ over the group is at most $2(U+1)^4p^{-1}\|\Psi_{v,\nu}\|_2^2$. Summing over the groups, and using \eqref{eq:pl} for the modulus $m$ and \eqref{eq:fold-norm}, we obtain
\[
 \sum_{x\in\cG_q}|B_qf(x)|^2\lesssim\frac{U^4}p\sum_{v,\nu}\|\Psi_{v,\nu}\|_2^2
 \lesssim\frac{U^4}p\|F_q\|_2^2\lesssim\frac{U^8}Y\|f\|_{\ell^2}^2.
\]
Thus $\|\ind_{\cG_q}B_qf\|_{L^2_R}\lesssim U^4Y^{-1/2}\|f\|_{L^2_R}$ for every $q$, and Minkowski's inequality in \eqref{eq:model} completes the proof.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:main}}

We first combine the preceding lemmas into estimates on $\Z^4$ at a fixed scale. Let $R\ge R_0$ be dyadic, where $R_0$ is a sufficiently large constant, and let $n_R:\Z^4\to\cN_R$ be an arbitrary function. Define
\[
 T_Rf(x)=\sum_{q\in\cQ_R\setminus\cB_R}A^q_{n_R(x)}f(x).
\]
We tile $\Z^4$ by the cubes $x_0+C_R$ with $x_0\in R\Z^4$. On each of them we fix a decomposition of $C_R$ into quadratic subsets $\Omega_i$ and the sets $\cE$ and $\cG$, as at the beginning of this section, for the function $x\mapsto n_R(x_0+x)$. Let $\Omega_R^\mathrm{quad}$, $\cE_R$ and $\cG_R$ denote the unions over all the cubes of the translates by $x_0$ of the sets $\bigcup_i\Omega_i$, $\cE$ and $\cG$, respectively. These three sets partition $\Z^4$.

\begin{proposition}\label{prop:scale}
The following estimates hold uniformly in the function $n_R$.
\begin{enumerate}
\item There is an absolute constant $c>0$ such that
\[
 \|\ind_{\cE_R\cup\cG_R}T_Rf\|_{\ell^2(\Z^4)}\lesssim\big(R^{-c}+\exp(-\cL^{1/4}/4)\big)\|f\|_{\ell^2(\Z^4)}.
\]
\item For every $2<s\le8/3$ there is $c(s)>0$ such that
\[
 \|\ind_{\Omega_R^\mathrm{quad}}T_Rf\|_{\ell^s(\Z^4)}\lesssim_sR^{-c(s)}\|f\|_{\ell^s(\Z^4)}.
\]
\end{enumerate}
\end{proposition}

\begin{proof}
Fix a cube $x_0+C_R$. We apply Lemma~\ref{lem:transfer} three times, with $\Sigma$ the set of pairs $(q,x)$ such that $q\in\cQ\setminus\cB$ and $x$ belongs to $\cE_R$, to $\cG_R$, or to $\Omega_R^\mathrm{quad}$, respectively. In each case the restriction of $T_Rf$ to the corresponding part of the cube is a sum over $k\in\Z^4$ of operators of the form \eqref{eq:model}, applied to modulations of $f$ and multiplied by $O(U^9(1+|k|)^{-8})$, and the coefficients of these operators are supported in $\Sigma$.

In the first case Lemma~\ref{lem:E} applies to each of these operators, and in the second case Lemma~\ref{lem:G} applies. Taking $\eps=\eta/12$ in Lemma~\ref{lem:E} and summing over $k$, we obtain
\[
 \|\ind_{\cE_R\cup\cG_R}T_Rf\|_{\ell^2(x_0+C_R)}\lesssim U^{9}\big(R^{-\eta/12}+U^4(\cL/Y)^{1/2}+U^6K^{-1/4}\big)\|f\|_{\ell^2(x_0+C_R^+)}.
\]
Here the normalizations of the measures on the two sides agree. The cubes $x_0+C_R^+$ with $x_0\in R\Z^4$ cover each point of $\Z^4$ exactly $9^4$ times. Squaring and summing over $x_0$ gives (1), since $U=\cL^{10}$ and $Y=\exp(\cL^{1/4})$.

In the third case, let $B$ be one of the operators which arise. Its coefficients vanish outside $\bigcup_i\Omega_i$. Applying Lemma~\ref{lem:gain} to the restriction of the coefficients to each of the nonempty sets $\Omega_i$, of which there are at most $R^{1/1000}$, and summing, we find that
\[
 \|Bf\|_{L^2_R}\lesssim R^{-9/1000}\|f\|_\infty.
\]
On the other hand $\|Bf\|_{L^3_R}\lesssim_\eps R^\eps\|f\|_{L^2_R}$ by Lemma~\ref{lem:basic}. The operator $B$ is linear, since the radius function and the coefficients are fixed. We interpolate between these two estimates by the Riesz--Thorin theorem, giving weight $1/4$ to the first. Both reciprocal exponents are then equal to $3/8$, and with $\eps=1/1000$ we obtain
\[
 \|Bf\|_{L^{8/3}_R}\lesssim R^{-9/4000+3/4000}\|f\|_{L^{8/3}_R}\le R^{-1/1000}\|f\|_{L^{8/3}_R}.
\]
Interpolating once more with the bound $\|Bf\|_{L^2_R}\lesssim U^4\|f\|_{L^2_R}$ of Lemma~\ref{lem:basic}, we obtain
\[
 \|Bf\|_{L^s_R}\lesssim U^4R^{-\theta_s/1000}\|f\|_{L^s_R},\qquad\theta_s=4-\frac8s\in(0,1],
\]
for $2<s\le8/3$. Summing over $k$ as before, raising to the power $s$, and summing over the cubes gives (2) with any $c(s)<\theta_s/1000$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
The case $s=\infty$ is trivial, since the $A_n$ are averages. Fix $2<s\le8/3$, and let $f:\Z^4\to\C$ be finitely supported. The intervals $[R^2,4R^2)$ with $R$ dyadic partition $[1,\infty)$. The maximal function over the squared radii $n<R_0^2$ is at most $g^{(0)}=\sum_{n<R_0^2}|A_nf|$, and $\|g^{(0)}\|_{\ell^2}\le R_0^2\|f\|_{\ell^2}$.

Let $R\ge R_0$ be dyadic. For every $x$ choose $n_R(x)\in\cN_R$ so that $|A_nf(x)|$, $n\in\cN_R$, is largest for $n=n_R(x)$, and define $T_R$ as above with this choice. By \eqref{eq:delta},
\[
 \sup_{n\in\cN_R}|A_nf(x)|\le\sup_{n\in\cN_R}\Big|\sum_{q<R/U}A_n^qf(x)\Big|+\sup_{n\in\cN_R}\Big|\sum_{q\in\cB_R}A_n^qf(x)\Big|+|T_Rf(x)|.
\]
Denote the three terms on the right by $g_R^{(1)}(x)$, $g_R^{(2)}(x)$ and $|T_Rf(x)|$. The second part of Proposition~\ref{prop:low} gives $\|\sup_Rg_R^{(1)}\|_{\ell^2}\lesssim\|f\|_{\ell^2}$. The first part of that proposition and Lemma~\ref{lem:exception} give
\[
 \|g_R^{(2)}\|_{\ell^2}\lesssim\sum_{q\in\cB_R}\frac1q\,\|f\|_{\ell^2}\lesssim \cL^{-3/4}\log\cL\,\|f\|_{\ell^2}.
\]
With $R=2^j$ this bound is $O(j^{-3/4}\log j)$, and $\sum_jj^{-3/2}(\log j)^2<\infty$. We bound the supremum over $R$ of the functions $g_R^{(2)}$ and $|\ind_{\cE_R\cup\cG_R}T_Rf|$ by the square root of the sum of their squares, and the supremum of the functions $|\ind_{\Omega^\mathrm{quad}_R}T_Rf|$ by the $\ell^s$ sum. By the preceding display and by Proposition~\ref{prop:scale}, whose estimates are uniform in the functions $n_R$, these sums are bounded on $\ell^2$ and on $\ell^s$, respectively. Here we use that the bounds in Proposition~\ref{prop:scale} are summable over the dyadic values of $R$, after squaring in the first case and after raising them to the power $s$ in the second. Collecting the terms, we conclude that
\begin{equation}\label{eq:g-plus-h}
 \mathcal Mf\le G_1+G_2,\qquad\|G_1\|_{\ell^2}\lesssim\|f\|_{\ell^2},\qquad\|G_2\|_{\ell^s}\lesssim_s\|f\|_{\ell^s},
\end{equation}
for some functions $G_1,G_2\ge0$ depending on $f$.

The theorem follows from \eqref{eq:g-plus-h} and the trivial bound $\|\mathcal Mf\|_{\ell^\infty}\le\|f\|_{\ell^\infty}$ by the argument of the Marcinkiewicz interpolation theorem. Let $s<r<\infty$ and $f\in\ell^r(\Z^4)$, and for $\lambda>0$ let $f^\lambda=f\ind_{|f|>\lambda}$, which is finitely supported. Since $\mathcal M$ is sublinear and $\mathcal M(f-f^\lambda)\le\lambda$, we have $\mathcal Mf\le\mathcal Mf^\lambda+\lambda$. Applying \eqref{eq:g-plus-h} to $f^\lambda$ and using Chebyshev's inequality,
\[
 |\{\mathcal Mf>3\lambda\}|\le|\{\mathcal Mf^\lambda>2\lambda\}|\lesssim_s\lambda^{-2}\sum_{|f(x)|>\lambda}|f(x)|^2+\lambda^{-s}\sum_{|f(x)|>\lambda}|f(x)|^s.
\]
Multiplying by $\lambda^{r-1}$ and integrating over $\lambda>0$, we obtain
\[
 \|\mathcal Mf\|_{\ell^r}^r\lesssim_{r,s}\sum_x|f(x)|^2\int_0^{|f(x)|}\lambda^{r-3}\dd\lambda+\sum_x|f(x)|^s\int_0^{|f(x)|}\lambda^{r-s-1}\dd\lambda\lesssim_{r,s}\|f\|_{\ell^r}^r,
\]
where the integrals converge because $r>s>2$. Since $s>2$ was arbitrary, this proves the theorem for every $2<r<\infty$.
\end{proof}

\section{The small denominators}\label{sec:small}

In this section we prove Proposition~\ref{prop:low}. The argument is in the spirit of the treatment of the main terms in \cite{MSW}. The operators $A_n^q$ are convolution operators, and we begin by computing their multipliers. A single denominator is then estimated directly. For the sum over $q<R/U$ we group the terms according to the reduced form $u/d$ of the spatial frequency, factor the arithmetic part of the multiplier, and estimate the contribution of each $d$ by the Hardy--Littlewood maximal function and a square function. The number of terms is controlled by the overlap of certain neighborhoods of the fractions $u/d$.

For $f\in\ell^2(\Z^4)$ we write $\wh f(\xi)=\sum_xf(x)e(-x\cdot\xi)$, where $\xi\in\T^4=\R^4/\Z^4$, and we identify functions on $\T^4$ with periodic functions on $\R^4$. In this section $|\cdot|_\infty$ also denotes the distance to the origin in $\T^4$ in the maximum norm.

\subsection{The multipliers}

For a unit $a$ modulo $q$, $m\in\Z^4$ and $n\in\Z$ let
\[
 G_q(a,m)=q^{-4}\sum_{z\in(\Z/q\Z)^4}e_q\big(aQ(z)-m\cdot z\big),\qquad
 \cK_q(n,m)=\sideset{}{^*}\sum_ae_q(-an)\,G_q(a,m).
\]
Both depend only on the residue of $m$ modulo $q$, and summing over $a$ first gives
\begin{equation}\label{eq:K-avg}
 \cK_q(n,m)=q^{-4}\sum_{z\in(\Z/q\Z)^4}c_q\big(Q(z)-n\big)\,e_q(-m\cdot z).
\end{equation}
The sum $G_q(a,m)$ is a product of four one-dimensional Gauss sums. If $g=\sum_{z\bmod q}e_q(az^2+bz)$, then
\[
 |g|^2=\sum_{z,k}e_q\big(a(2zk+k^2)+bk\big)=q\sum_{k:\ q\mid2k}e_q(ak^2+bk),
\]
so that $|g|^2\le2q$, and $|g|^2=q$ if $q$ is odd. Therefore
\begin{equation}\label{eq:gauss}
 |G_q(a,m)|\le4q^{-2}.
\end{equation}
If $q$ is odd, then
\begin{equation}\label{eq:gauss-odd}
 G_q(a,0)=q^{-2}.
\end{equation}
To see this, let $g=\sum_{z\bmod q}e_q(az^2)$, so that $G_q(a,0)=q^{-4}g^4$. Since $q$ is odd, there are integers $\alpha$ and $\beta$ with $\alpha^2+\beta^2\equiv-1\pmod q$; this follows from the pigeonhole principle for prime moduli, and then from Hensel's lemma and the Chinese remainder theorem. The substitution $(x,y)\mapsto(\alpha x+\beta y,-\beta x+\alpha y)$ is invertible modulo $q$ and replaces $x^2+y^2$ by $-(x^2+y^2)$. Hence $g^2=\overline g^{\,2}$, so $g^2$ is real, and $g^4=|g|^4=q^2$.

Next, for $v\in\R$ and $\zeta\in\R^4$ let
\[
 I(v,\zeta)=\int_{\R^4}W(y)\,e\big(vQ(y)-\zeta\cdot y\big)\dd y,\qquad V=1+|v|.
\]

\begin{lemma}\label{lem:osc}
For every $N\ge0$,
\begin{equation}\label{eq:osc}
 |I(v,\zeta)|+|\nabla_\zeta I(v,\zeta)|\lesssim_NV^{-2}\big(1+|\zeta|/V\big)^{-N}.
\end{equation}
\end{lemma}

\begin{proof}
The gradient $\nabla_\zeta I$ is an integral of the same form, with $W(y)$ replaced by $-2\pi iyW(y)$, so it suffices to estimate $I$. Suppose first that $|\zeta|\ge12|v|$. On the support of $W$ we have $|y|<3$, and the gradient $2vy-\zeta$ of the phase has length at least $|\zeta|/2$, while its derivatives are $O(|\zeta|)$. Integrating by parts $N+2$ times gives $|I(v,\zeta)|\lesssim_N(1+|\zeta|)^{-N-2}$. This implies \eqref{eq:osc}, because $1+|\zeta|\ge\max\{V,1+|\zeta|/V\}$ in this range. Suppose now that $|\zeta|<12|v|$. Then $1+|\zeta|/V\le13$, and we must show that $|I(v,\zeta)|\lesssim V^{-2}$. The function $I(v,\cdot)$ is the Fourier transform of $W(y)e(vQ(y))$, and hence the convolution of $\wh W$ with the Fourier transform of $e(vQ(y))$, which is a function of modulus $(2|v|)^{-2}$. Thus $|I(v,\zeta)|\le\|\wh W\|_1(2|v|)^{-2}$, and the trivial bound $|I(v,\zeta)|\le\|W\|_1$ completes the proof.
\end{proof}

\begin{lemma}\label{lem:poisson}
Let $n\in\cN_R$ and $q\le20R$, and write $t=n/R^2$. Then $A_n^q$ is the Fourier multiplier operator on $\Z^4$ with symbol
\begin{equation}\label{eq:poisson}
 \frac{\gamma_R\,\kappa(n)}t\int_\R\wh h_{q/R}(v)\,e(-tv)\sum_{m\in\Z^4}\cK_q(n,m)\,I\Big(v,R\Big(\xi-\frac mq\Big)\Big)\dd v.
\end{equation}
\end{lemma}

\begin{proof}
By \eqref{eq:Aq}, $A_n^q$ is the operator of convolution with the function
\[
 k(y)=\frac{\gamma_R\,\kappa(n)}{tR^4}\,c_q\big(Q(y)-n\big)\,W\Big(\frac yR\Big)\,h_{q/R}\Big(Q\Big(\frac yR\Big)-t\Big).
\]
We insert the Fourier inversion formula $h_{q/R}(z)=\int\wh h_{q/R}(v)e(vz)\dd v$ and expand the Ramanujan sum. This expresses $\wh k(\xi)$ as
\[
 \frac{\gamma_R\,\kappa(n)}{tR^4}\int_\R\wh h_{q/R}(v)\,e(-tv)\sideset{}{^*}\sum_ae_q(-an)\Big[\sum_{y\in\Z^4}e_q(aQ(y))\,\Phi(y)\Big]\dd v,
\]
where $\Phi(y)=W(y/R)\,e(vQ(y/R)-y\cdot\xi)$. We split the sum over $y$ into residue classes $y\equiv z$ modulo $q$, on which the factor $e_q(aQ(y))$ is constant, and apply the Poisson summation formula to each class:
\[
 \sum_{y\equiv z\ (\mathrm{mod}\ q)}\Phi(y)=q^{-4}\sum_{m\in\Z^4}e_q(m\cdot z)\int_{\R^4}\Phi(y)\,e\Big(-\frac{m\cdot y}q\Big)\dd y
 =\frac{R^4}{q^4}\sum_{m\in\Z^4}e_q(m\cdot z)\,I\Big(v,R\Big(\xi+\frac mq\Big)\Big).
\]
Summing over $z$ and replacing $m$ by $-m$, we find that the expression in brackets equals $R^4\sum_mG_q(a,m)\,I(v,R(\xi-m/q))$. All the sums and integrals converge absolutely by \eqref{eq:hs}, \eqref{eq:gauss} and \eqref{eq:osc}, and the lemma follows.
\end{proof}

\subsection{A single denominator}

We now prove the first part of Proposition~\ref{prop:low}. Fix $q\le20R$ and let $s=q/R\le20$. For a unit $a$ modulo $q$ and $v\in\R$ let $M_{a,v}$ denote the Fourier multiplier operator with symbol
\[
 \mu_{a,v}(\xi)=\sum_{m\in\Z^4}G_q(a,m)\,I\Big(v,R\Big(\xi-\frac mq\Big)\Big).
\]
These operators do not depend on $n$. By Lemma~\ref{lem:poisson} and the definition of $\cK_q$, and since $\gamma_R\le2$, $\kappa(n)\le1$ and $t\ge1$, we have pointwise
\begin{equation}\label{eq:pointwise}
 \sup_{n\in\cN_R}|A_n^qf(x)|\le2\int_\R|\wh h_s(v)|\sideset{}{^*}\sum_a|M_{a,v}f(x)|\dd v.
\end{equation}
For fixed $\xi$ the points $R(\xi-m/q)$, $m\in\Z^4$, form a translate of the lattice $s^{-1}\Z^4$, and a ball of radius $r$ contains $O((1+sr)^4)$ of them. Lemma~\ref{lem:osc} with $N=5$ therefore gives
\begin{equation}\label{eq:lattice-sum}
 \sum_{m\in\Z^4}\Big|I\Big(v,R\Big(\xi-\frac mq\Big)\Big)\Big|\lesssim V^{-2}(1+sV)^4,
\end{equation}
and so $\|\mu_{a,v}\|_\infty\lesssim q^{-2}V^{-2}(1+sV)^4$ by \eqref{eq:gauss}. There are at most $q$ units $a$, and $1+sV\le21(1+s|v|)$. By Plancherel's theorem, Minkowski's inequality, and \eqref{eq:hs} with $N=4$,
\[
 \Big\|\sup_{n\in\cN_R}|A_n^qf|\Big\|_{\ell^2}\lesssim\frac1q\int_\R(1+s|v|)^{-4}\,V^{-2}(1+sV)^4\dd v\,\|f\|_{\ell^2}\lesssim\frac1q\,\|f\|_{\ell^2}.
\]
This proves the first part of Proposition~\ref{prop:low}.

We turn to the second part. From now on $q<R/U$, and we assume that $R\ge R_0$ for a sufficiently large constant $R_0$. The first step is to localize the spatial frequency to a neighborhood of the fractions $m/q$ whose size does not depend on $q$. Let $\psi$ be a smooth function on $\R^4$ which equals one for $|\zeta|_\infty\le1$ and is supported in $|\zeta|_\infty\le2$, and let
\[
 H=H_R=\cL^3,\qquad\phi_{R,v}(\zeta)=\psi(\zeta/H)\,I(v,\zeta).
\]
Let $\widetilde A_n^q$ denote the Fourier multiplier operator whose symbol is obtained from \eqref{eq:poisson} by replacing $I$ with $\phi_{R,v}$.

\begin{lemma}\label{lem:cutoff}
For every $q<R/U$,
\[
 \Big\|\sup_{n\in\cN_R}\big|A_n^qf-\widetilde A_n^qf\big|\Big\|_{\ell^2}\lesssim\frac1{qH}\,\|f\|_{\ell^2}.
\]
\end{lemma}

\begin{proof}
We argue as above, with $I(v,\zeta)$ replaced by $(1-\psi(\zeta/H))I(v,\zeta)$, which vanishes for $|\zeta|\le H$. If $V\ge H$ we use \eqref{eq:lattice-sum}. If $V<H$, then Lemma~\ref{lem:osc} with $N=9$ shows that $|I(v,\zeta)|\lesssim V^{-2}(V/H)^4(1+|\zeta|/V)^{-5}$ for $|\zeta|\ge H$, and the left-hand side of \eqref{eq:lattice-sum} is replaced by $O(V^2H^{-4}(1+sV)^4)$. The norm in question is therefore at most a constant multiple of
\[
 \frac1q\Big(\int_{V<H}V^2H^{-4}\dd v+\int_{V\ge H}V^{-2}\dd v\Big)\lesssim\frac1{qH}.\qedhere
\]
\end{proof}

Summing the bound of Lemma~\ref{lem:cutoff} over $q<R/U$, we see that the difference between $\sum_qA_n^q$ and $\sum_q\widetilde A_n^q$ is a maximal operator of norm $O(\cL/H)=O(\cL^{-2})$ at scale $R$. With $R=2^j$ this is $O(j^{-2})$, which is square summable, so the supremum over $R$ of these differences is bounded on $\ell^2$. It remains to prove that
\begin{equation}\label{eq:main-low}
 \Big\|\sup_{R\ge R_0}\,\sup_{n\in\cN_R}\Big|\sum_{q<R/U}\widetilde A_n^qf\Big|\Big\|_{\ell^2}\lesssim\|f\|_{\ell^2}.
\end{equation}

\subsection{Reduction of the spatial fractions}

Since $2H/R<1/2$, the function
\[
 \phi^\mathrm{per}_{R,v}(\xi)=\sum_{k\in\Z^4}\phi_{R,v}\big(R(\xi-k)\big)
\]
on $\T^4$ is supported in the cube $|\xi|_\infty\le2H/R$, and at most one term is nonzero for each $\xi$. For $d\ge1$ let $\cV_d$ be the set of $u\in(\Z/d\Z)^4$ with $\gcd(u_1,\ldots,u_4,d)=1$, and let $\cD(d)$ be the set of positive integers $b$ which are divisible by $d$ and all of whose prime factors divide $d$. Every $m\in\Z^4$ can be written uniquely modulo $q$ as $m\equiv(q/d)u$ with $d\mid q$ and $u\in\cV_d$, so that $m/q$ is congruent to the reduced fraction $u/d$ modulo $\Z^4$. Furthermore, the pairs $(q,d)$ with $d\mid q$ correspond bijectively to the triples $(d,b,r)$ with $b\in\cD(d)$ and $\gcd(r,d)=1$, through $q=br$. Since $\cK_q(n,m)$ depends only on $m$ modulo $q$, it follows that
\begin{equation}\label{eq:regroup-1}
 \sum_{q<R/U}\ \sum_{m\in\Z^4}\cK_q(n,m)\,\phi_{R,v}\Big(R\Big(\xi-\frac mq\Big)\Big)
 =\sum_{d\ge1}\ \sum_{b\in\cD(d)}\ \sum_{\substack{r<R/(bU)\\ \gcd(r,d)=1}}\ \sum_{u\in\cV_d}\cK_{br}\Big(n,\frac{br}du\Big)\,\phi^\mathrm{per}_{R,v}\Big(\xi-\frac ud\Big).
\end{equation}
The arithmetic factor is described by the following lemma. The second estimate is the only place in this section where the condition $4\nmid n$ is used, beyond the bound $\kappa(n)\le1$.

\begin{lemma}\label{lem:arith}
The sums $\cK_q(n,m)$ have the following properties.
\begin{enumerate}
\item Let $b\in\cD(d)$, $\gcd(r,d)=1$ and $u\in\Z^4$. Then
\begin{equation}\label{eq:factor}
 \cK_{br}\Big(n,\frac{br}du\Big)=\cK_b\Big(n,\frac bdu\Big)\,\cK_r(n,0).
\end{equation}
\item If $4\nmid n$, then
\begin{equation}\label{eq:knorm-1}
 \kappa(n)\sum_{r\ge1}|\cK_r(n,0)|\le1.
\end{equation}
\item For every $b\ge1$ and $m\in\Z^4$,
\begin{equation}\label{eq:knorm-2}
 \sum_{\nu\bmod b}|\cK_b(\nu,m)|^2\le16\,b^{-2}.
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
Let $q=br$ and $m=(q/d)u$. In \eqref{eq:K-avg} we have $e_q(-m\cdot z)=e_d(-u\cdot z)$, which depends only on the residue of $z$ modulo $b$, since $d\mid b$. As $b$ and $r$ are coprime, we may identify $z$ modulo $q$ with a pair of residues modulo $b$ and $r$, and $c_q=c_bc_r$. The average \eqref{eq:K-avg} therefore factors as the product of the averages for the moduli $b$ and $r$, the first with the character $e_d(-u\cdot z)=e_b(-(b/d)u\cdot z)$ and the second with the trivial character. This proves \eqref{eq:factor}.

The same argument with $u=0$ shows that $\cK_{br}(n,0)=\cK_b(n,0)\cK_r(n,0)$ whenever $b$ and $r$ are coprime. If $r$ is odd, then $\cK_r(n,0)=r^{-2}c_r(n)$ by \eqref{eq:gauss-odd}, and $|c_r(n)|\le\sum_{a\mid\gcd(r,n)}a$ \cite[Section~16.6]{HW}. If $r=2^k$ with $k\ge1$, then \eqref{eq:gauss} gives $|\cK_r(n,0)|\le2^{k-1}\cdot4\cdot2^{-2k}=2^{1-k}$, and so $\sum_{k\ge0}|\cK_{2^k}(n,0)|\le3$. Hence
\[
 \sum_{r\ge1}|\cK_r(n,0)|\le3\sum_{r\ \mathrm{odd}}r^{-2}\sum_{a\mid\gcd(r,n)}a\le3\sum_{a\mid n}a\sum_{a\mid r}r^{-2}=3\zeta(2)\sum_{a\mid n}\frac1a.
\]
By \eqref{eq:kappa}, the right-hand side is $3\zeta(2)/(8\kappa(n))\le1/\kappa(n)$ when $4\nmid n$, which is \eqref{eq:knorm-1}. Finally, Parseval's identity in $\nu$ and \eqref{eq:gauss} give
\[
 \sum_{\nu\bmod b}|\cK_b(\nu,m)|^2=b\sideset{}{^*}\sum_a|G_b(a,m)|^2\le16\,b^{-2}.\qedhere
\]
\end{proof}

The regrouping in \eqref{eq:regroup-1} is valid term by term, and so it may be applied with the weights $\wh h_{q/R}(v)$, which depend only on $q=br$. By Lemma~\ref{lem:poisson} and \eqref{eq:factor}, the operator $\sum_{q<R/U}\widetilde A_n^q$ has the symbol
\begin{equation}\label{eq:regroup}
 \sum_{d\ge1}\ \sum_{b\in\cD(d)}\ \frac{\gamma_R}t\int_\R e(-tv)\,\sigma_{d,b}(n,v)\sum_{u\in\cV_d}\cK_b\Big(n,\frac bdu\Big)\,\phi^\mathrm{per}_{R,v}\Big(\xi-\frac ud\Big)\dd v,
\end{equation}
where
\[
 \sigma_{d,b}(n,v)=\kappa(n)\sum_{\substack{r<R/(bU)\\ \gcd(r,d)=1}}\cK_r(n,0)\,\wh h_{br/R}(v).
\]
Let $A_n^{d,b}$ denote the operator whose symbol is the term of \eqref{eq:regroup} with the given $d$ and $b$. It vanishes unless $R>bU$. By the second part of Lemma~\ref{lem:arith} and \eqref{eq:hs} with $N=0$,
\begin{equation}\label{eq:scalar}
 |\sigma_{d,b}(n,v)|\lesssim1
\end{equation}
uniformly in all the parameters. No decay of $\wh h$ is used here; the integrability in $v$ will come from Lemma~\ref{lem:osc}.

\subsection{A fixed reduced denominator}

For $d\ge1$ let
\[
 \delta_d=\frac1{20\,d\,(\log3d)^6},
\]
and let $\cP_d$ denote the Fourier projection onto the union of the cubes $\{\xi:|\xi-u/d|_\infty\le\delta_d\}$ over $u\in\cV_d$. The cubes of this size centered at the distinct points of $d^{-1}\Z^4/\Z^4$ are disjoint. If $R\ge R_0$ and $d<R/U$, then $\log3d\le\cL$ and
\begin{equation}\label{eq:H-delta}
 \frac{2H}R\cdot\frac1{\delta_d}=\frac{40\,d\,(\log3d)^6\cL^3}R\le\frac{40}{\cL}\le1.
\end{equation}
The logarithmic factor in the definition of $\delta_d$ will make the overlap of these sets for different $d$ small, and \eqref{eq:H-delta} is the reason for the restriction to the denominators $q<R/U$.

\begin{lemma}\label{lem:fixed}
For every $d\ge1$ and $b\in\cD(d)$,
\begin{equation}\label{eq:fixed}
 \Big\|\sup_{R\ge R_0}\,\sup_{n\in\cN_R}|A_n^{d,b}f|\Big\|_{\ell^2}\lesssim\frac1b\,\|\cP_df\|_{\ell^2}.
\end{equation}
\end{lemma}

The proof rests on a maximal estimate for the operators which remain after the arithmetic factors are removed. Let $\Lambda_{d,R,v}$ denote the Fourier multiplier operator with symbol
\[
 \lambda_{d,R,v}(\xi)=\sum_{u\in(\Z/d\Z)^4}\phi^\mathrm{per}_{R,v}\Big(\xi-\frac ud\Big),
\]
where the sum is over all residues, reduced or not.

\begin{lemma}\label{lem:max}
For every $d\ge1$ and $v\in\R$, with the supremum taken over the dyadic $R\ge R_0$ such that $R>dU$ (recall that $U$ depends on $R$),
\[
 \Big\|\sup_R|\Lambda_{d,R,v}g|\Big\|_{\ell^2}\lesssim V^{-2}\big(\log2V\big)^{1/2}\|g\|_{\ell^2}.
\]
\end{lemma}

\begin{proof}
We write $\phi_{R,v}=\phi^0_v+\phi^1_{R,v}$, where $\phi^0_v(\zeta)=I(v,0)\psi(\zeta)$, and decompose $\lambda_{d,R,v}$ and $\Lambda_{d,R,v}$ accordingly. Note that $\phi_v^0$ involves the cutoff $\psi(\zeta)$ and not $\psi(\zeta/H)$.

The first part of $\Lambda_{d,R,v}$ is the operator of convolution with the function
\[
 \sum_{u\in(\Z/d\Z)^4}e\Big(\frac{x\cdot u}d\Big)\int_{\R^4}I(v,0)\,\psi(R\xi)\,e(x\cdot\xi)\dd\xi
 =I(v,0)\,\Big(\frac dR\Big)^4\ind_{d\Z^4}(x)\,\check\psi\Big(\frac xR\Big),
\]
where $\check\psi$ is the inverse Fourier transform of $\psi$. By Lemma~\ref{lem:osc} this function is bounded by a constant multiple of $V^{-2}(d/R)^4\ind_{d\Z^4}(x)(1+|x|/R)^{-6}$. Since $R\ge d$, the supremum over $R$ of the corresponding convolutions is dominated by $V^{-2}$ times the Hardy--Littlewood maximal function on the cosets of $d\Z^4$. This part therefore has norm $O(V^{-2})$.

For the second part we claim that
\begin{equation}\label{eq:phi1}
 |\phi^1_{R,v}(\zeta)|\lesssim V^{-2}\min\big\{|\zeta|,\,1,\,(V/|\zeta|)^2\big\}
\end{equation}
uniformly in $R$. If $|\zeta|_\infty\le1$ then $\phi^1_{R,v}(\zeta)=I(v,\zeta)-I(v,0)$, and the bound follows from the estimate for the gradient in \eqref{eq:osc}. If $|\zeta|_\infty>1$ we use \eqref{eq:osc} with $N=2$ for $I(v,\zeta)$, and the bound $|I(v,0)\psi(\zeta)|\lesssim V^{-2}\ind_{|\zeta|\le4}$. This proves the claim. Moreover $\phi^1_{R,v}$ is supported in $|\zeta|_\infty\le2H$. By \eqref{eq:H-delta}, for every $R$ in the supremum the corresponding part of $\lambda_{d,R,v}$ is supported in the union of the disjoint cubes $|\xi-u/d|_\infty\le\delta_d$, $u\in(\Z/d\Z)^4$, and on the cube with center $u/d$ it equals $\phi^1_{R,v}(R(\xi-u/d))$. The cubes do not depend on $R$. We bound the supremum over $R$ by the square function, and by Plancherel's theorem the square of its norm is at most
\[
 \sup_{z\in\R^4}\ \sum_{R\ \mathrm{dyadic}}|\phi^1_{R,v}(Rz)|^2\lesssim V^{-4}\log2V.
\]
Here we used \eqref{eq:phi1}: the dyadic $R$ with $R|z|\le1$ or $R|z|\ge V$ contribute $O(V^{-4})$, and there are $O(\log2V)$ others.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:fixed}]
For a residue $\nu$ modulo $b$ let $g_\nu$ be the function whose Fourier transform equals $\cK_b(\nu,(b/d)u)\wh f(\xi)$ on the cube $|\xi-u/d|_\infty\le\delta_d$, for each $u\in\cV_d$, and vanishes outside these cubes. By Plancherel's theorem and \eqref{eq:knorm-2},
\begin{equation}\label{eq:g-nu}
 \sum_{\nu\bmod b}\|g_\nu\|_{\ell^2}^2\le16\,b^{-2}\|\cP_df\|_{\ell^2}^2.
\end{equation}
Let $R\ge R_0$ satisfy $R>bU$, and let $n\in\cN_R$. Then $d\le b<R/U$, and by \eqref{eq:H-delta} the function $\phi^\mathrm{per}_{R,v}(\xi-u/d)$ is supported in the cube with center $u/d$. The terms of $\lambda_{d,R,v}$ with $u\notin\cV_d$ therefore vanish on the support of $\wh g_\nu$, and
\[
 \sum_{u\in\cV_d}\cK_b\Big(n,\frac bdu\Big)\,\phi^\mathrm{per}_{R,v}\Big(\xi-\frac ud\Big)\wh f(\xi)=\lambda_{d,R,v}(\xi)\,\wh g_{n\bmod b}(\xi).
\]
Consequently
\[
 A_n^{d,b}f=\frac{\gamma_R}t\int_\R e(-tv)\,\sigma_{d,b}(n,v)\,\Lambda_{d,R,v}\,g_{n\bmod b}\dd v.
\]
The functions $g_\nu$ depend only on $d$, $b$, $\nu$ and $f$, and the operators $\Lambda_{d,R,v}$ do not depend on $n$. By \eqref{eq:scalar},
\[
 \sup_{R\ge R_0}\,\sup_{n\in\cN_R}|A_n^{d,b}f(x)|\lesssim\int_\R\Big(\sum_{\nu\bmod b}\ \sup_R|\Lambda_{d,R,v}g_\nu(x)|^2\Big)^{1/2}\dd v,
\]
where the inner supremum is over the dyadic $R\ge R_0$ with $R>bU$. By Minkowski's inequality, Lemma~\ref{lem:max} and \eqref{eq:g-nu}, the $\ell^2$ norm of the right-hand side is at most a constant multiple of
\[
 \int_\R V^{-2}(\log2V)^{1/2}\dd v\cdot\frac1b\,\|\cP_df\|_{\ell^2}\lesssim\frac1b\,\|\cP_df\|_{\ell^2}.\qedhere
\]
\end{proof}

\subsection{Summation over the reduced denominators}

The elements of $\cD(d)$ are the products $db'$, where all prime factors of $b'$ divide $d$. Hence
\[
 \sum_{b\in\cD(d)}\frac1b=\frac1d\prod_{p\mid d}\Big(1-\frac1p\Big)^{-1}\lesssim\frac{\log3d}d.
\]
By \eqref{eq:regroup} and Lemma~\ref{lem:fixed}, the left-hand side of \eqref{eq:main-low} is therefore at most a constant multiple of
\begin{equation}\label{eq:d-sum}
 \sum_{d\ge1}\frac{\log3d}d\,\|\cP_df\|_{\ell^2}.
\end{equation}
The projections $\cP_d$ with different $d$ are not orthogonal, but their overlap is small.

\begin{lemma}\label{lem:overlap}
Let $D\ge1$. Every $\xi\in\T^4$ lies in the Fourier support of $\cP_d$ for at most
\[
 C\big(D^{3/4}+D(\log3D)^{-6}\big)
\]
integers $d$ with $D\le d<2D$.
\end{lemma}

\begin{proof}
Suppose that $D\le d<2D$ and that $|\xi-u/d|_\infty\le\delta_d$ with $u\in\cV_d$. The residue $u$ is determined by $d$ and $\xi$. For each coordinate $i$ write $u_i/d$ in lowest terms, with denominator $J_i=d/\gcd(u_i,d)$. Since $\gcd(u_1,\ldots,u_4,d)=1$, the least common multiple of $J_1,\ldots,J_4$ is $d$. Hence $J_i\ge d^{1/4}\ge D^{1/4}$ for some $i$, and $\xi_i$ lies within $\delta_d\le\delta_D$ of a reduced fraction with denominator $J_i$.

Fix a coordinate $i$ and a dyadic integer $J\ge D^{1/4}/2$. Distinct reduced fractions with denominators in $[J,2J)$ are separated by at least $1/(4J^2)$, so at most $1+8J^2\delta_D$ of them lie within $\delta_D$ of $\xi_i$. Each of their denominators divides at most $D/J+1\le3D/J$ integers $d\in[D,2D)$. The number of integers $d$ in question is therefore at most
\[
 4\sum_J\big(1+8J^2\delta_D\big)\frac{3D}J\lesssim D^{3/4}+\delta_DD^2,
\]
where the sum is over the dyadic $J$ with $D^{1/4}/2\le J<2D$.
\end{proof}

By Lemma~\ref{lem:overlap} and Plancherel's theorem, $\sum_{D\le d<2D}\|\cP_df\|_{\ell^2}^2\lesssim(D^{3/4}+D(\log3D)^{-6})\|f\|_{\ell^2}^2$. The Cauchy--Schwarz inequality therefore bounds the part of \eqref{eq:d-sum} with $D\le d<2D$ by a constant multiple of
\[
 \frac{\log3D}{D^{1/2}}\Big(D^{3/8}+\frac{D^{1/2}}{(\log3D)^{3}}\Big)\|f\|_{\ell^2}=\Big(\frac{\log3D}{D^{1/8}}+\frac1{(\log3D)^2}\Big)\|f\|_{\ell^2}.
\]
This is summable over the dyadic values of $D$, which proves \eqref{eq:main-low} and completes the proof of Proposition~\ref{prop:low}.


\begin{thebibliography}{99}
\raggedright

\bibitem{BD} J. Bourgain and C. Demeter, The proof of the $l^2$ decoupling conjecture, \emph{Ann. of Math.} (2) \textbf{182} (2015), no.~1, 351--389. \href{https://doi.org/10.4007/annals.2015.182.1.9}{doi:10.4007/annals.2015.182.1.9}.

\bibitem{Fulton} W. Fulton, \emph{Intersection Theory}, second edition, Ergebnisse der Mathematik und ihrer Grenzgebiete (3), vol.~2, Springer-Verlag, Berlin, 1998. \href{https://doi.org/10.1007/978-1-4612-1700-8}{doi:10.1007/978-1-4612-1700-8}.

\bibitem{HW} G. H. Hardy and E. M. Wright, \emph{An Introduction to the Theory of Numbers}, sixth edition, revised by D. R. Heath-Brown and J. H. Silverman, Oxford University Press, Oxford, 2008.

\bibitem{HB} D. R. Heath-Brown, A new form of the circle method, and its application to quadratic forms, \emph{J. Reine Angew. Math.} \textbf{481} (1996), 149--206. \href{https://doi.org/10.1515/crll.1996.481.149}{doi:10.1515/crll.1996.481.149}.

\bibitem{HughesThesis} K. Hughes, \emph{Arithmetic analogues in harmonic analysis: Results related to Waring's problem}, Ph.D. thesis, Princeton University, 2012. \href{https://theses-dissertations.princeton.edu/handle/88435/dsp01d217qp54b}{Princeton University repository}.

\bibitem{HughesSparse} K. Hughes, The discrete spherical averages over a family of sparse sequences, \emph{J. Anal. Math.} \textbf{138} (2019), no.~1, 1--21. \href{https://doi.org/10.1007/s11854-019-0020-z}{doi:10.1007/s11854-019-0020-z}.

\bibitem{Hughes} K. Hughes, $\ell^p$-improving for discrete spherical averages, \emph{Ann. H. Lebesgue} \textbf{3} (2020), 959--980. \href{https://doi.org/10.5802/ahl.50}{doi:10.5802/ahl.50}.

\bibitem{Ionescu} A. D. Ionescu, An endpoint estimate for the discrete spherical maximal function, \emph{Proc. Amer. Math. Soc.} \textbf{132} (2004), no.~5, 1411--1417. \href{https://doi.org/10.1090/S0002-9939-03-07207-1}{doi:10.1090/S0002-9939-03-07207-1}.

\bibitem{LL} X. Lai and S. Liu, Endpoint weak-type bounds for the discrete spherical maximal function, preprint, 2026. \href{https://arxiv.org/abs/2612.26937}{arXiv:2612.26937}.

\bibitem{LMNW} N. Lyall, \'A. Magyar, A. Newman and P. Woolfitt, The discrete spherical maximal function: A new proof of $\ell^2$-boundedness, \emph{Proc. Amer. Math. Soc.} \textbf{149} (2021), no.~12, 5305--5312. \href{https://doi.org/10.1090/proc/15639}{doi:10.1090/proc/15639}.

\bibitem{Magyar} \'A. Magyar, $L^p$-bounds for spherical maximal operators on $\Z^n$, \emph{Rev. Mat. Iberoam.} \textbf{13} (1997), no.~2, 307--317. \href{https://doi.org/10.4171/RMI/222}{doi:10.4171/RMI/222}.

\bibitem{MSW} \'A. Magyar, E. M. Stein and S. Wainger, Discrete analogues in harmonic analysis: Spherical averages, \emph{Ann. of Math.} (2) \textbf{155} (2002), no.~1, 189--208. \href{https://doi.org/10.2307/3062154}{doi:10.2307/3062154}.

\bibitem{Stein} E. M. Stein, Maximal functions. I. Spherical means, \emph{Proc. Natl. Acad. Sci. USA} \textbf{73} (1976), no.~7, 2174--2175. \href{https://doi.org/10.1073/pnas.73.7.2174}{doi:10.1073/pnas.73.7.2174}.

\end{thebibliography}
\end{document}